\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid
  \pdftrailerid{<\pdfmdfivesum file {main.tex}><\pdfmdfivesum file {main.tex}>}
\fi
\usepackage[hmargin=1.15in,vmargin=1.04in]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Universal Binary Codes in One Modular Form},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\nr}{\operatorname{nrd}}
\newcommand{\cok}{\operatorname{coker}}
\newcommand{\ord}{\operatorname{ord}}
\title{Universal Binary Codes in One Modular Form}
\author{Roy van Rijn}
\begin{document}
\raggedbottom
\begin{abstract}
One integral cusp form of weight $3/2$ and level $1724$ realizes
the uniform distribution on every binary linear code. Each bit reads one
coefficient at a squarefree index with a common moving prime.
One fixed pool works through dimension
$h$. For $h\ge3$ its minimum size equals the shortest length of
a minimal binary code of dimension $h$. Marking the complement
coset gives
$m(10,2)=29$, $m(11,2)\ge32$ and $m(12,2)\ge35$.
Optimizing separately, the least
possible maximum number of prime factors per index is
$2\lceil3h/4\rceil$ for $h\ge2$. The two minima hold together
in dimensions four through eight. In dimensions nine and ten the
optimal factor limit costs one extra prime. Several moving primes
give all minors of a uniform binary matrix. Under affine restrictions
on its entries we read any Boolean map and realize the uniform law
on any set of $2^k$ words. For arbitrary word length the optimal
worst-case factor count per minor is of order $2^{k/2}/\sqrt{k}$.
The Nordstrom--Robinson code needs five factors. Its bits prescribe
two-Selmer dimensions, and a common further twist gives independent
geometric exponents on the surviving planes.
With one moving prime and vanishing first bit, the next bit gives
all binary linear codes at relative density $3/4$, sharp for the
parity code under adjacency and congruence selection.
\end{abstract}
\maketitle

\section{One prime for a whole word}

Can one read a uniformly distributed codeword from a fixed Fourier
expansion by varying just one prime? Consider a parity check with
three coordinates. For the form $g(z)=\sum_{n\ge1}c(n)e^{2\pi inz}$
of Section~\ref{sec:form}, choose a prime $q\equiv3\bmod4$
with Legendre symbol $(q/431)=-1$. The three readings are
\[
 \frac14\big(c(13\cdot73\cdot89q),\
              c(13\cdot73\cdot37q),\
              c(13\cdot73\cdot17q)\big)\pmod2 .
\]
The third bit is always the sum of the first two. Each possible
word occurs with relative natural density $1/4$. For example, the
undivided coefficients give
\[
\begin{array}{r@{\qquad}rrr@{\qquad}c}
 \toprule
 q &89&37&17&\text{word}\\ \midrule
 7&-32&0&-24&000\\
 43&60&24&-20&101\\
 79&-56&-4&12&011\\
 31&-28&4&-8&110\\ \bottomrule
\end{array}
\]
The same form works for arbitrarily many simultaneous checks.
Appendix~B details the finite computations.

Let $\PP$ consist of the odd primes $p$ with $(p/431)=-1$,
and $\PP_i$ of those in $\PP$ congruent to $i$ modulo four.
Fix a finite pool $F\subset\PP_1$. For each coordinate choose an
odd-cardinality subset $S\subset F$ and read
\begin{equation}\label{eq:bit}
 b_S(q)=2^{-(|S|+1)/2}\,c\Big(q\prod_{p\in S}p\Big)\pmod2,
 \qquad q\in\PP_3 .
\end{equation}
The quotient is an integer. Repeated subsets are allowed. Each bit
must itself be a reading, even a coordinate identically zero.
Except in Sections~7.4--7.8, a code means a subspace of $\F^m$ with
its coordinates in the given order. We call $F$ universal through dimension $h$ if every such code
of dimension at most $h$, for every finite $m$, can be obtained with
all outputs in the code and all words equally frequent in natural
density. The denominator for relative density counts admissible
primes up to the same bound as the numerator.

\begin{theorem}[Uniform words and optimal costs]\label{thm:main}
For the single form $g\in S_{3/2}(\Gamma_0(1724))$ every finite
list of readings gives the uniform law on a binary linear code.
Conversely, universal pools exist through every dimension $h$.
Each word of a realized dimension-$b$ code has relative density
$2^{-b}$, also after restricting $q$ to any fixed reduced progression
compatible with $\PP_3$.

Let $N(h)$ be the minimum pool size and $L(h)$ the minimum possible
upper bound on $|S|+1$ for universal readings, allowing any finite
pool in the second minimum. Then
\[
 N(h)=m(h,2)\quad(h\ge3),\qquad
 L(h)=2\left\lceil\frac{3h}{4}\right\rceil\quad(h\ge2),
\]
where $m(h,2)$ is the shortest length of a minimal binary linear
code of dimension $h$. For $h\ge3$ one can attain $N(h)$ using
at most $2h$ factors per index. The factor optimum for $h\ge2$ can be attained with
at most $6h$ fixed primes and exactly $L(h)$ factors in every index.
\end{theorem}

A minimal code has no strict support inclusion between nonzero
words. The first equality reduces one extremal problem to another.
The costs count primes irrespective of size and are minimized
separately. For $h=4$ the same nine primes attain both minima.
Every coordinate then uses the test $c(n)\equiv8\bmod16$.
Section~\ref{sec:small} determines joint attainability through
dimension ten. For $h\equiv0,1\bmod4$, $h\ge4$, this amounts to
finding enough independent lines in a smallest strong blocking set.

\subsection*{Why a linear code appears}
Think of the primes as vertices. A coefficient bit on an even set
counts perfect matchings modulo two. Every matching uses the
moving vertex exactly once. Choosing its partner leaves a matching
on fixed vertices, so the bit is a linear form in the new edges.
All patterns of these edges occur equally often. The question becomes
which linear forms can be obtained by choosing induced subgraphs.
Asking for a single code with all possible generator columns forces
a whole subspace of forms. The kernels of the induced adjacency
matrices then force a strong blocking set, even at vertices where
those forms always have zero coordinate.

The arithmetic difficulty is to identify the bit. A formula of
Cai, Shu and Tian \cite[Theorem 1.2]{CST} relates the square of a
coefficient to a central value. To read a bit one needs its exact
valuation when a two-Selmer group vanishes, and strict inequality
otherwise. We prove this comparison for the twists needed here.
Kato's rational divisibility leaves a power of two undetermined.
Four modular-symbol differences and a calculation over a field of
degree twelve give matching degrees on the two sides and remove
that ambiguity.

With several moving primes we can read all minors of one matrix
by the same matching rule. Section~\ref{sec:matrices} deduces a
uniform law on binary Grassmannians and prescribes simultaneous
two-Selmer dimensions. Choosing primes successively only requires
the one-prime law. For a common bound on all primes we also prove
a bilinear estimate in the cubic field of a two-torsion point.

Setting just the off-diagonal entries of a two by two matrix to
zero lets us read two independent bits and their product. Valiant's
path construction extends this observation to any Boolean map.
Affine equations on the entries leave the inputs uniform, so a
bijection onto any set of $N=2^k$ words gives its uniform law
(Corollary~\ref{cor:nonlinear}). How much does this cost?
A total of $O(N)$ fixed and moving primes suffices for arbitrary
word length. To minimize the number of factors in a single reading
we instead compress a truth table into a determinant with affine
entries. Theorem~\ref{thm:nonlinearcost} gives matching orders of
growth for both problems and shows why the two bounds cannot hold
together.

For a concrete nonlinear example, the sixteen bits of a
Nordstrom--Robinson word fit in a six by four matrix. The
carries in addition modulo four share a row of this matrix.
We determine the least minor orders for Gray readings in
given generator digits and obtain bounds for both the Kerdock
family and its quaternary dual
(Proposition~\ref{prop:octacode} and Theorem~\ref{thm:gray}).

The same words prescribe the two-Selmer dimensions of a list
of twists. A complementary minor equal to one keeps every
kernel of a singular reading two-dimensional in the prime graph.
Theorem~\ref{thm:sha} uses these minors to separate the pairings
on the planes. One further common twist then gives a joint law
for the complete two-primary Tate--Shafarevich groups.

Section~\ref{sec:next} returns to one moving prime and asks
what the next bit can do when the matching parity is always zero.
On a two-dimensional kernel this bit measures a Cassels--Tate
pairing. We choose auxiliary primes that preserve one pairing on
all the required planes. This gives linear words directly.
One coordinate now has probability $7/16$ of being one if it
ever is, so uniformity requires a restriction on the moving prime.

\subsection*{Related results}
Smith \cite[Theorems 2.1--2.2 and Table 2]{Smith} expresses parity
formulas for congruent-number twists using determinants. That curve
has full rational two-torsion. Here the residual image is $S_3$,
and all the determinants are principal minors of one alternating
matrix. The local ingredients come from Mazur--Rubin \cite{MR}
and Klagsbrun--Mazur--Rubin \cite{KMR}. For curves with full
rational two-torsion, Pan and Tian \cite[Theorem 2.8]{PanTian}
describe two-Selmer ranks by coranks of R\'edei matrices. Here a
single choice of primes controls the twists indexed by all square
submatrices of an arbitrary binary matrix.

Cameron's prime example
\cite[Sections 1.1--1.2]{Cam} realizes the random graph by quadratic
residues. In our graph even a progression fixing residues at all
old vertices leaves the new column uniform. On the coding side we
use the classical connection between minimal codes and strong
blocking sets \cite[Definition 2.6 and Theorem 2.8]{ABDN}.
The additional problems are to recover such a set from arbitrary
readings and to control the number of vertices used in one reading.

\section{From matchings to codes}\label{sec:graph}

We prove the following arithmetic statement in
Sections~\ref{sec:form}--\ref{sec:switch} and Appendix~A.
For an even finite $U\subset\PP$, put $P_U=\prod_{p\in U}p$ and
\[
 n_U=\begin{cases}P_U & P_U\equiv3\bmod4,\\
                   3P_U & P_U\equiv1\bmod4.\end{cases}
\]
The prime $3$ is outside $\PP$. It is unnecessary in \eqref{eq:bit}.

\begin{theorem}[Arithmetic graph]\label{thm:graph}
There is a simple graph with binary adjacency matrix $A$ on $\PP$
such that, for every even $U$,
\begin{equation}\label{eq:match}
 2^{-|U|/2}c(n_U)\in\Z,\qquad
 2^{-|U|/2}c(n_U)\equiv\det A[U]\pmod2 .
\end{equation}
Here $A[U]$ denotes the principal submatrix, with empty determinant one.
Given any $m$ distinct old vertices, each adjacency column to them
has relative natural density $2^{-m}$ among new primes in either
$\PP_i$, also in any compatible fixed reduced progression.
\end{theorem}

Compatibility means that the congruence, the indicated class modulo
four and a nonzero nonsquare class modulo 431 can hold together.
Successively adjoining vertices in $\PP_1$ realizes every finite
simple graph on a pool. In the determinant, inverse permutations
cancel except for involutions, and fixed points contribute zero.
Thus the determinant counts perfect matchings modulo two.

For $q\in\PP_3$ put $X(q)=(A_{iq})_{i\in F}$. Define $w_S\in\F^F$
by zero outside $S$ and by
\[
 (w_S)_i=\det A[S\setminus\{i\}]\quad(i\in S).
\]
Expanding at the partner of $q$ gives $b_S(q)=w_S^{\mathsf T}X(q)$.
This proves the forward distribution assertion, since every fibre
over the image of a linear map has the same size. In the opening
example the edge $13,73$ is absent. The columns of $89,37,17$ on
these two vertices are $01,10,11$, respectively, by the pair case
of \eqref{eq:match}. Thus the three readings are the two input
bits and their sum.

\begin{lemma}[A test using the simplex code]\label{lem:simplex}
The row $w_S$ is nonzero precisely when $A[S]$ has nullity one.
It then generates its kernel after restriction to $S$. A pool is
universal through dimension $h$ exactly when the available rows
contain every element of some $h$-dimensional subspace $W\le\F^F$,
including zero. This also holds with prescribed allowed subset sizes.
\end{lemma}
\begin{proof}
An odd alternating matrix is singular. Its adjugate vanishes at
nullity greater than one. At nullity one the adjugate is nonzero
and symmetric with image the kernel line, so it equals $uu^{\mathsf T}$
for the unique nonzero kernel vector $u$. Its diagonal is $u$.

Request the code with all $2^h$ binary columns of height $h$ as
generator columns, the simplex code with a zero coordinate appended.
The basis columns must give independent rows, since the image has
dimension $h$. All other columns give the prescribed sums of these
rows since every input $X$ occurs. Conversely, a basis of $W$ gives
a uniform $h$-bit input. Pad any generator matrix of rank $b\le h$
with zero rows to height $h$ and choose one reading for each resulting
linear form. Every word has $2^{h-b}$ preimages.
\end{proof}

\begin{lemma}[Forced columns]\label{lem:force}
Suppose every element of $W$ occurs among the available rows.
Parametrize $W$ linearly and bijectively by $u\mapsto w(u)$ from
$\F^h$. At an active vertex $i$, where $w_i$ is not identically
zero, set $d_i(u)=w_i(u)$. Elsewhere put $d_i(u)=(A[F]w(u))_i$.
At active vertices $(A[F]w(u))_i$ vanishes identically.
For $u\ne0$ and $w_S=w(u)$ the columns $d_i$ at active vertices
outside $S$ and inactive vertices inside $S$ span $u^\perp$
in the dual space.
\end{lemma}
\begin{proof}
Whenever $w_i(u)=1$, the vertex lies in $S$ and the kernel equation
holds there. A linear functional vanishing on the affine hyperplane
$w_i(u)=1$ vanishes everywhere. All the indicated columns annihilate
$u$. If they also annihilate $z$, then $w(z)$ vanishes off $S$ and
$A[F]w(z)$ vanishes on $S$. The kernel line gives
$w(z)\in\langle w(u)\rangle$, whence $z\in\langle u\rangle$.
Take annihilators.
\end{proof}

\section{Two extremal problems}\label{sec:cost}

\subsection{The number of fixed primes}
A binary strong blocking set in dimension $h$ is a set of nonzero
columns meeting every hyperplane in a spanning set. Its minimum
cardinality equals $m(h,2)$ for $h\ge2$. Indeed, evaluating on the
columns gives a code in which the word for $z$ is supported within
the word for $u\ne0$ precisely when $z$ annihilates all columns in
$u^\perp$. The spanning property is therefore equivalent to
minimality for a full-rank generator matrix. A blocking set spans
the whole space since the hyperplanes do, and zero and repeated
columns can be dropped in minimizing the length.

The forced columns, after these deletions, give $N(h)\ge m(h,2)$.
For the reverse inequality when $h\ge3$, choose coordinates so a
smallest strong blocking set contains $e_1,\ldots,e_h$. Make these
vertices independent in the graph. Use each remaining column as
the neighbourhood of an auxiliary vertex on the first $h$.
Edges between auxiliary vertices are arbitrary.

Let $T$ be the support of $u\ne0$, of size $s$. Projecting away the
basis columns outside $T$ shows that the auxiliary columns annihilating
$u$ span, on $T$, the even subspace. Choose $s-1$ restricting to a
basis. On $T$ together with their vertices the matrix is
\[
  \begin{pmatrix}0&D\\D^{\mathsf T}&B\end{pmatrix}.
\]
Independence of the columns of $D$ forces the auxiliary coordinates
of a kernel vector to vanish. The kernel of $D^{\mathsf T}$ on $T$
is the constant line. This realizes $u$ extended by zeros with $2s$
factors, including $q$. Three independent-set vertices read zero.
The simplex test proves the equality and the $2h$ bound.

For perspective, $m(h,2)\le\lceil(2h-1)/\log_2(4/3)\rceil$.
With $n$ independent uniform columns, failure requires missing
$H\setminus K$ for a hyperplane $H$ and a hyperplane $K$ within it.
Each such difference occupies a quarter of the space. The union
bound $(2^h-1)(2^{h-1}-1)(3/4)^n$ is less than one at the stated
ceiling. This is the binary probabilistic bound of
\cite[Theorem 2.11]{ABDN}.

\subsection{The lower bound on the number of factors}
Choose a row $w(u)$ of greatest weight $s$ in $W$, with support
$T$. Let $r$ be the rank of the active columns outside $T$.
Any $S$ reading this row contains $T$. The active columns outside
$S$ have rank at most $r$. By the forced columns lemma, at least
$h-1-r$ inactive vertices belong to $S$. Consequently
\begin{equation}\label{eq:size}
 |S|+1\ge s+h-r .
\end{equation}
The columns on $T$ have rank $h$. Otherwise a nonzero row vanishing
on $T$ could be added to increase the weight. Choose a basis of $h$
columns on $T$ and $r$ independent active columns off $T$. Choose
$y$ taking value one on these $r$ columns. Then $y+u$ also takes
value one there. Their evaluations on the chosen basis are complementary.
One row thus has weight at least $r+\lceil h/2\rceil$.
Maximality and \eqref{eq:size} give at least $h+\lceil h/2\rceil$
factors. Rounding up to an even integer gives $2\lceil3h/4\rceil$.

\subsection{Attaining the bound with a common modulus}
Write $h=2k+e\ge2$ with $e\in\{0,1\}$. Use $k$ disjoint triples
with no edges within a triple and all edges between triples, and
$e$ further isolated vertices. Let $W$ consist of the even vectors
on each triple and an arbitrary bit on the singleton if present.
Extend by zero on all auxiliary vertices introduced below.

For each $0\ne w\in W$ choose two vertices in each triple containing
its support there, taking the first two for an empty support.
Include the singleton if present, giving a set $T_w$ of size $h$.
The kernel $K_w$ of $A[T_w]$ contains $w|_{T_w}$ and has dimension
\[
 d=k+(k\bmod2)+e .
\]
Indeed, if $s_i$ is the sum on pair $i$, the equations are
$\sum_{j\ne i}s_j=0$ for every $i$. All pair sums are zero for even
$k$ and may be any common bit for odd $k$. Each pair also has one
free coordinate.

Add $a=\lceil5(h+d-1)/2\rceil$ independent-set vertices with
independent uniform neighbourhoods on the old vertices.
For fixed $w$, their restrictions give independent uniform forms
on $K_w$. Those vanishing on $w$ must span its annihilator.
Failure means that for some nonzero coset $z+\langle w\rangle$
in $K_w/\langle w\rangle$ none takes the values $(0,1)$ on $(w,z)$.
The probability of some failure, over all $w$, is at most
\[
 (2^h-1)(2^{d-1}-1)(3/4)^a<1
\]
since $(3/4)^5<1/4$. Thus one choice works simultaneously.
The pool has size $3k+e+a\le6h$, using $d\le h$ for $h=2,3$
and $d\le h/2+3/2$ for $h\ge4$.

For $w\ne0$ adjoin $d-1$ vertices giving a basis of that annihilator.
Write $D$ for their columns on $T_w$. Pairing the equation
$A[T_w]x+Dy=0$ with $K_w$ forces $y=0$. Now $x\in K_w$ and
$D^{\mathsf T}x=0$ leave precisely the desired line. For zero use
$h+d-1\ge3$ auxiliaries alone. In both cases the number of factors
is $h+d=2\lceil3h/4\rceil$, as seen by considering $k$ modulo two.
The modulus for the coefficient test is $2^{1+(h+d)/2}$ throughout.
This completes the proof of Theorem~\ref{thm:main} given
Theorem~\ref{thm:graph}.

\section{Small pools and bounds from minimal codes}\label{sec:small}

\begin{proposition}\label{prop:small}
Let $N_{=}(h)$ minimize pool size subject to exactly $L(h)$
factors in each index. The first values are
\[
\begin{array}{c|rrrr}
 h&1&2&3&4\\ \hline
 N(h)&3&4&6&9\\
 L(h)&4&4&6&6\\
 N_{=}(h)&4&4&7&9
\end{array}
\]
\end{proposition}
\begin{proof}
A zero reading needs at least three fixed vertices. Three isolated
vertices give zero and a singleton gives a nonzero row. At constant
size three we need another triple. Add a fourth vertex joined to
one of the three. A triple with that edge and an isolated vertex
reads a nonzero row. In dimension two, three vertices give only
four odd subsets, and the three singletons cannot all lie in a
plane. A star on four vertices works. The three leaves read zero,
and the centre with two leaves reads their sum.

We include the short argument for the known values $m(3,2)=6$
and $m(4,2)=9$ (see \cite[Section 4]{CK}). In a strong blocking set
the columns outside each hyperplane span the ambient space.
Otherwise two nonzero words have disjoint supports, contradicting
minimality by taking their sum. Each nonzero word therefore has
weight at least $h$. Summing gives $2^{h-1}n\ge h(2^h-1)$ for
$n$ columns, hence $n\ge6,8$ respectively. For $h=4,n=8$ every
nonzero weight is four or five since each hyperplane contains at
least three columns. The total is 64, so exactly four words have
odd weight. A linear parity functional gives zero or eight such words.

For $h=3$ take all nonzero triples except $111$. Each plane still
contains two independent columns. At constant six factors there
are only $\binom65=6$ readings on this pool, too few for eight rows.
Repeat one column to form a matrix $G$ on seven positions. Pull back
a nondegenerate alternating form from the four-dimensional quotient
by the row space of $G$. For the word indexed by $u\ne0$, delete
two positions whose columns span $u^\perp$. The remaining coordinate
space intersects the row space in that word's line, hence surjects
onto the quotient. The restricted form has exactly that kernel line.
Deleting the repeated pair instead leaves at least two kernel
dimensions and reads zero.

For $h=4$ take two independent triples $(A_i)$ and $(B_i)$ with
every cross edge. Add vertices $R_i$ adjacent on the triples to
exactly $A_i,B_i$ for $1\le i\le3$. The target rows are even on
each triple and zero elsewhere. For two nonempty pairs choose an
index $i$ common to their index sets and take both pairs and $R_i$.
On the pairs alone the kernel consists of vectors constant on each
pair. The column of $R_i$ pairs nontrivially with this kernel, so
the kernel equation forces its own coordinate to vanish and equates
the two constants. For just one nonempty pair choose $i$ outside
it and any pair containing $i$ on the other side. Now $R_i$ kills
just the other constant. Five vertices from the triples alone
have rank at most two and read zero. This supplies all sixteen rows
and proves the remaining upper bounds.
\end{proof}

\subsection*{A Hamming code at six factors}
In the last construction one may use
\[
 A=(101,257,317),\quad B=(577,557,617),\quad R=(233,421,181).
\]
Here $A,B,R$ denote ordered lists of primes. On each triple
use the differences of adjacencies to $q$ of the second and third
vertices from the first. In lexicographic order from $0000$ to
$1111$ on these four bits, witnesses are
\[
 487,131,331,103,167,43,239,191,83,7,199,499,383,79,47,31 .
\]
For inputs $x_1,\ldots,x_4$ take the four inputs followed by
$x_1+x_2+x_3$, $x_1+x_2+x_4$, $x_1+x_3+x_4$. The corresponding
parity-check matrix has all seven nonzero binary triples as columns,
giving the $[7,4,3]$ Hamming code. Each sum specifies an even subset
on each triple, hence a single coefficient. For example $x_1+x_2+x_3$
uses $A_2,A_3,B_1,B_2,R_2$ and $q$. Each word has density $1/16$.
Determining $N_{=}(h)$ in general remains a separate question.

\subsection*{Marking the complement coset}
The two weight bounds on a minimal code can be used together.
Write $n_2(K,d)$ for the shortest length of a binary linear code
of dimension $K$ and minimum distance at least $d$.

\begin{lemma}\label{lem:marker}
For any minimal binary $[n,k]$ code $C$, $k\ge1$, the code
\[
 C^+=\{(c,0),\,(\mathbf1+c,1):c\in C\}
\]
has parameters $[n+1,k+1,\ge k]$. Thus $m(k,2)\ge n_2(k+1,k)-1$.
\end{lemma}
\begin{proof}
For a nonzero word the columns on its support span the whole
space, since a disjoint nonzero word would violate minimality
via their sum. The remaining columns span a hyperplane. Hence
$k\le\operatorname{wt}(c)\le n-k+1$ for $c\ne0$. Adjoining the
all-ones row to $(C,0)$ raises the dimension by one and gives each
new word weight $n+1-\operatorname{wt}(c)\ge k$.
\end{proof}

Here is the effect on Table~2 of Chubenko and Kurz \cite{CK}.
The nine exact values for $k=1,\ldots,9$ remain
$1,3,6,9,13,15,20,24,26$. In the remaining rows we keep their
upper bounds. For $k\ge3$ each interval applies also to $N(k)$.
\[
\begin{array}{c|rrrrrrrr}
 k&10&11&12&13&14&15&16&17\\ \hline
 \text{Table 2 lower bound }b&28&31&34&39&41&45&47&51\\
 \text{upper bound}&29&35&38&43&48&52&56&62\\
 \text{lower bound with marker}&29&32&35&40&42&45&47&52
\end{array}
\]
For the last entry we use the tabulated distance bound specified
below. We give direct proofs for the first three improvements.

\begin{proposition}\label{prop:marker}
We have $m(10,2)=29$, $m(11,2)\ge32$ and $m(12,2)\ge35$.
\end{proposition}
\begin{proof}
For attainment in dimension ten take the identity columns and
the following ten-bit columns from \cite[p.~17, left]{CK}, read
with the first row as the low bit,
\[
\begin{gathered}
365,\ 375,\ 791,\ 91,\ 613,\ 197,\ 313,\ 153,\ 457,\ 470,\\
678,\ 582,\ 1018,\ 170,\ 330,\ 658,\ 802,\ 828,\ 960 .
\end{gathered}
\]
For each $1\le u<1024$ the columns orthogonal to $u$ span
$512$ vectors. To check this, start with $\{0\}$ and for each
such column $v$ take the union of the current set with its
translate by $v$. This is the strong blocking condition.

For the lower bounds suppose the length is at most $b$. Remove
zero and repeated columns and add distinct nonzero columns up to
$b$. The hyperplane spanning condition persists. The marked code
$D=C^+$ contains $\mathbf1$ and has distinct columns, since its
extra column lies over zero.

For a binary linear code $T$ of length $l$ write $A_w,B_j$ for
the numbers of words of weights $w,j$ in $T,T^\perp$ respectively.
We use
\begin{equation}\label{eq:moments}
 |T|B_j=\sum_w A_w K_j(w),\qquad
 K_j(w)=[z^j](1-z)^w(1+z)^{l-w}.
\end{equation}
Indeed, summing $(-1)^{a\cdot x}$ over $x\in T$ and vectors $a$
of weight $j$ in either order gives the two sides.

For $k=11$ take $T=D$ of length 32. Complementation leaves only
weights $11$ through $21$ besides $0,32$. The polynomial
\[
 F=65K_0+25K_2+3K_4+5K_{30}+55K_{32}
\]
takes value $122880$ at both ends and is nonpositive on the
eleven interior weights. Thus
$65\cdot4096\le\sum_w A_w F(w)\le2\cdot122880$, a contradiction.

For $k=10,12$ we need a divisibility constraint on the weight
counts. On any even code $T$ the function $q(x)=\operatorname{wt}(x)/2
\bmod 2$ is quadratic with polar form $x\cdot y$. Put
\[
 W(a)=\sum_{x\in T}(-1)^{q(x)+a\cdot x},\quad
 Q=W(0),\qquad S=\sum_{i=1}^{l}W(e_i).
\]
Writing the second variable in the square as $x+z$ gives
\[
 W(a)^2=|T|\sum_{z\in T\cap T^\perp}(-1)^{q(z)+a\cdot z}.
\]
On this intersection $q$ is linear. Thus every nonzero $W(a)$
has the same magnitude $H$, a power of two. Some $W(a)$ is
nonzero since their sum over $a\in\F^l$ is $2^l$. In particular
$H$ divides both $Q$ and $S$, with $|Q|\le H$ and $|S|\le lH$.
Their coefficients on $A_w$ are $(-1)^{w/2}$ and
$(l-2w)(-1)^{w/2}$ respectively.

Now $D$ has odd length $3k-1$, so $D=E\oplus\langle\mathbf1\rangle$
with $E$ its even subcode of dimension $k$. The nonzero weights
in $E$ are even and lie between $k$ and $2k-2$ by complementation.
Its columns are distinct, since adding $\mathbf1$ cannot
distinguish two equal columns.

First suppose $E$ has no zero column. Take $T=E$ and write
$x=B_3$, $y=B_4$. We have $A_0=B_0=1$, $B_1=B_2=0$.
For length 29 solve \eqref{eq:moments} for $j=0,\ldots,4$ on
weights $10,12,14,16,18$. Substituting in the $j=5$ equation
and the two sign sums gives
\[
 \begin{aligned}
 A_{12}&=4-16y, & B_5&=181-10x+y,\\
 Q&=-1472+64x-64y, & S+3Q&=-2944-256y .
 \end{aligned}
\]
Hence $y=0$, $x\le18$ and $Q\le-320$. But $H$ divides
$2944=128\cdot23$, so $H\le128$.
For length 35 use the same five equations and $Q$ on the six
even weights from 12 to 22. Again substituting for $B_5$ and
$S$ gives
\[
 11A_{14}+8B_5=-1000-256y-53Q/32,\qquad
 S-Q=22784-512x+512y .
\]
The first identity forces $Q<-512$. The second gives
$S-Q\equiv256\bmod512$, so $H\le256$.

Finally suppose $E$ has a zero column. Delete it and adjoin the
all-ones row on the remaining $l=3k-2$ coordinates. This gives
an even code $T$ of dimension $k+1$ since $2k-2<l$. Its other
nonzero weights still lie between $k$ and $2k-2$. Again
$B_1=B_2=0$. Pairing $A_w=A_{l-w}$ in \eqref{eq:moments} for
$j=0,2,4$ with $y=B_4$ gives
\[
\begin{aligned}
 l=28\qquad & A_{12}+A_{16}=126-64y,\qquad Q=-1792-128y,\\
 l=34\qquad & S=35328+1024y .
\end{aligned}
\]
For $l=28$, $y\le1$ puts $|Q|$ strictly between consecutive
powers of two. For $l=34$, $S\equiv512\bmod1024$ gives $H\le512$,
whereas $S>34\cdot512$. This exhausts the cases.
\end{proof}

\subsection*{The remaining rows}
Write $d_2(l,K)$ for the largest minimum distance at length $l$
and dimension $K$. An exclusion at distance $d$ also rules out
higher distances at those parameters. Puncture in a minimum word
until the distance drops to $d$, then pad with zero coordinates.

Bouyuklieva and Bouyukliev \cite[Proposition 2]{BB} exclude a
binary linear $[41,14,14]$ code. Pad shorter codes by zeros. For $k=13$ the marker at $b=39$
gives $[40,14,\ge13]$. An overall parity bit gives the forbidden
parameters. For $k=14$ it gives $[42,15,\ge14]$. Shortening at
the marker, that is, retaining only words with last bit zero and
deleting it, gives the same contradiction. In this row the
original minimum weight already suffices.

For $k=17$ use $d_2(35,17)\le8$ from Grassl's tables \cite{Grassl}.
A marked code at $b=51$ would give $[52,18,\ge17]$. Reduce to
distance 17 as above and delete the support of a weight-17 word
$v$. The kernel is $\langle v\rangle$. For a word outside it, the
weights of that word and its sum with $v$ add to 17 plus twice
the surviving weight. Hence the image is $[35,17,\ge9]$.
Thus $m(17,2)\ge52$ subject to the tabulated exclusion.
For $k=15,16$ the upper bounds on $d_2(46,16)$ and $d_2(48,17)$
in \cite{Grassl} are 15 and 16, so the distance test alone gives
no increase.

\subsection*{Optimizing both costs}
Write $N_{\le}(h)$ for the minimum pool with factor count at most
$L(h)$ in every reading. Recall that $N_{=}(h)$ requires equality
in every reading, including zero. Put
\[
 p=2\lfloor h/4\rfloor,\qquad h=2p+b,\quad 0\le b\le3,
 \qquad L(h)=2h-p .
\]
A line here consists of the three columns $x,y,x+y$ with $x,y$
independent. Call lines independent when their two-dimensional
spans form a direct sum.

\begin{theorem}[Joint costs]\label{thm:jointcost}
Let $h\ge4$. Then $N_{\le}(h)$ is at most the least size
of a strong blocking set containing $p$ independent lines,
with equality if $b=0$ or $1$. The next six dimensions give
\[
\begin{array}{c|rrrrrr}
h &5&6&7&8&9&10\\ \hline
N(h)&13&15&20&24&26&29\\
L(h)&8&10&12&12&14&16\\
N_{\le}(h)&13&15&20&24&27&30\\
N_{=}(h)&13&16&20&24&27\text{--}28&30
\end{array}
\]
At minimum pool size in dimensions nine and ten the best possible
factor limits are respectively 16 and 18.
\end{theorem}

Thus the two original minima hold together in dimensions five
through eight. In dimension six the requirement of one common
factor count costs one more prime. In dimensions nine and ten
even varying the count cannot recover the two separate minima.
The proof below gives the constructions. Appendix~\ref{sec:jointproof}
proves necessity, gives an exact rank test in every higher dimension
and details the finite exclusions. We use the minimal lengths through
dimension nine and the uniqueness in dimension six from
\cite[Section 4]{CK}.

\subsection*{Choosing the active columns}
Split a strong blocking set into a spanning list $X$ of $h+c$
active columns, $c$ even, and a remaining list $Y$ of helpers.
Write $r_X(u),r_Y(u)$ for the ranks of the columns on each side
annihilated by $u$. Put $W=\{uX:u\in\F^h\}$. Here $X$ is also
the matrix with those columns. Use on the active vertices the
pullback of any nonsingular alternating form on $\F^{h+c}/W$.
Join each helper to a selection of active vertices whose columns
sum to the helper column. The other edges are arbitrary.

\begin{lemma}[Splitting the hyperplane basis]\label{lem:split}
For $u\ne0$, one can read $uX$ extended by zeros with
$2h+c-2i$ factors for every integer
\[
                 h-1-r_Y(u)\le i\le r_X(u).
\]
\end{lemma}
\begin{proof}
Choose a basis of $u^\perp$ with $i$ active columns and $h-1-i$
helpers. Starting with a maximal independent active list and
completing it by helpers gives the upper endpoint. While more
helpers can enter, one outside the span of the chosen helpers
can replace an active column by basis exchange. This reaches the
lower endpoint.

Omit the $i$ chosen active vertices and include the chosen helpers.
The remaining active coordinate space surjects onto the quotient
by $W$, since $W$ projects onto the omitted coordinates.
Its restricted radical therefore consists precisely of the $u'X$
vanishing on the omitted coordinates. The helper forms are
independent on this radical by the basis choice. Pairing a kernel
vector with the radical forces every helper entry to vanish.
The remaining equations leave just the required line.
\end{proof}

For the optimum limit take $i\ge(c+p)/2$. For a constant count
take $i=(c+p)/2$, which additionally requires enough helper rank.
For zero in the constructions below take the first $L-1$ vertices
in active-first order, with $L$ the desired factor limit. If this
uses only active vertices the rank is at most $c$. If it takes
$j$ helpers, nullity is at least $h-j$. In each use below the
nullity is at least three.

In particular, suppose the set contains $c$ odd circuits with
independent spans. A circuit is a minimally dependent set. Extend
bases of the circuits to an ambient basis from the set and include
the last point of every circuit to obtain $X$. Each circuit has a
zero under every evaluation, so $r_X(u)\ge c$. This gives the
factor limit $2h-c$ for even $2\le c\le p$, including zero by the
preceding count. Taking $c=p$ lines proves the sufficient direction.

For the witnesses take $X$ to be the identity followed by $E$,
low bit first. Put $P=(3,12)$ and $Q=(3,12,48,192)$. The last
two rows keep the smallest pool.
{\small
\[
\begin{array}{rrll}
 h&n&E&Y\\ \hline
 5&13&P&7,9,22,26,29,31\\
 6&15&P&25,30,38,43,48,53,63\\
 6&16&3,12,20,44&25,31,37,43,50,58\\
 7&20&3,12,115,17&38,41,62,71,74,94,108,119,121\\
 8&24&Q&25,36,59,69,92,106,131,174,189,201,215,242\\
 9&27&Q&280,295,305,332,341,354,387,413,425,446,458,479,486,500\\
 9&28&Q&39,61,91,182,207,250,285,308,367,374,408,441,447,476,481\\
10&30&Q&311,356,395,433,489,537,638,696,717,722,768,814,838,867,919,988\\
 9&26&P&102,120,146,190,213,239,325,346,364,375,388,423,447,462,497\\
10&29&15,240&58,91,185,317,421,483,564,611,687,690,711,847,892,920,937,989,1009
\end{array}
\]}
For each nonzero mask $u$ retain columns with even intersection
with $u$ and row reduce. The combined rank is $h-1$ throughout.
For $(h,n)=(6,15),(9,27),(9,26),(10,29)$ use the upper endpoint
of the lemma. For the other six rows the interval always contains
$(c+p)/2$. For example at $(7,20)$ the minimum ranks on the
two sides are both three, so one omits three active vertices
and adds three helpers. The supplement \texttt{pools.py} gives
the fixed primes and selects a support for every mask. Its counts
use $3ab$ for a pair of fixed primes $a,b$ as in \eqref{eq:match}.
For instance, in dimension five the active primes and helpers are
\[
 (13,73,257,281,509,1361,1993),\qquad (3373,269,113,577,101,941).
\]

\section{The form and a ratio of central values}\label{sec:form}

Use the elliptic curve
\[
 E_0\colon y^2+xy+y=x^3-x^2-9x-8 .
\]
It has discriminant $-431$, conductor 431, and $a_2=-1$, $a_3=3$,
where $a_l=l+1-\#E_0(\mathbb F_l)$ at good primes, with
$\mathbb F_l$ the field of $l$ elements.
It is semistable, hence modular by \cite[Theorem 0.4]{Wiles}.
The nonzero two-torsion abscissae are the roots of
$4x^3-3x^2-34x-31$, given by $x=(3y^2+7y)/8$ with $y^3-y-8=0$.
This irreducible cubic defines a field of discriminant $-431$ in
which two splits completely. Thus $V=E_0[2]$ has image $S_3$ and
sign field $\Q(\sqrt{-431})$. By quadratic reciprocity the primes
in $\PP$ act by transpositions. The prime 3 acts by a three-cycle.

\subsection{Quaternionic construction}
Let $B=(-1,-431)_{\Q}$, ramified at $431,\infty$, with generators
$i,j$ of squares $-1,-431$ and $ij=-ji$. Use the maximal order
\[
 O=\langle 1,i,(1+j)/2,i(1+j)/2\rangle_{\Z}
\]
(closed under multiplication and of reduced discriminant 431).
For representatives $I_s$ of the right ideal classes let $O_s$
be their left orders and $w_s=|O_s^\times|/2$.
On functions on the classes use the Hecke operator summing over
right subideals of relative norm $l$. Let $f=(f_s)$ be the primitive
integral eigenfunction for $E_0$ with value 3 at the unique class
of weight 3. Define, with $B^0$ the trace-zero space,
\begin{equation}\label{eq:form}
 g(z)=\frac12\sum_s\frac{f_s}{w_s}
       \sum_{v\in(\Z+2O_s)\cap B^0}e^{2\pi i z\,\nr(v)} .
\end{equation}

We detail the finite calculation fixing this definition.
Start with $O$ and then use primes $23\le p<200$ in increasing order.
Modulo $p$ represent $i,j$ by
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right)$
with $a^2+b^2=-431$ modulo $p$. Take preimages of the matrices killed on the
left by each projective row. These are right ideals of norm $p$.
For ideals $I_s,I_t$ of norms $p_s,p_t$ use the integral norm
\[
 Q_{st}(x)=\nr(x)/(p_sp_t),\qquad x\in I_s\overline{I_t}.
\]
Indeed $x/p_t$ runs through the left multipliers taking $I_t$
into $I_s$, by local principality. Its image has relative norm
$Q_{st}(x)$. Thus representation of one tests equivalence. Retain
inequivalent classes until 37 have been found. Counting norm one
on the diagonal gives $2w_s$ and $\sum 1/w_s=430/12$, the full
mass by \cite[Theorem 25.1.1]{Voight}. The number of representations
of $l$ divided by $2w_t$ is the $(s,t)$ entry of the Hecke matrix,
since generators of the same image differ by a unit.

The $-1$ space at two has dimension two. Imposing eigenvalue 3 at
three leaves dimension one. It is the required line by the
weight-two correspondence in \cite[pp.~2526--2527]{CST}, using
the diagonal class pairing of weights $w_s$ to pass to functions.
Clearing denominators in a primitive generator gives
\[
 w_s\mid f_s,\qquad \sum_s f_s/w_s=0,\qquad c(3)=1 .
\]
For the last count project $2O_s$ to the pure quaternion coordinates
and count norm three with diagonal metric $(1,431,431)$ in
\eqref{eq:form}. An exact enumeration for a Gram matrix $G$ at
bound $b$ uses $x_i^2\le b(G^{-1})_{ii}$ and completion of squares.

The vector $\sum(f_s/w_s)[I_s]$ has degree zero. Conjugating ideals
to use \cite[Propositions 1.10--1.11]{PT}, the map
$x\mapsto2x-\operatorname{tr}(x)$ identifies $O_s/\Z$ with the
lattice in \eqref{eq:form} and its norm with minus the discriminant.
In that reference $\Omega(O_s)=1$ and $L(O_s)=431$.
At split places a matrix of discriminant one exists and the order
is trace self-dual. At 431 write the maximal order as $R+R\pi_B$,
with $R$ the unramified quadratic integers and $\pi_B^2=431$
acting by conjugation on $R$. There is an element of unit
discriminant in $R$ and the trace dual $R+R\pi_B^{-1}$ has norm
ideal $431^{-1}\Z_{431}$. Thus $g$ is cuspidal of weight $3/2$,
level 1724 and trivial character. Its positive coefficients are
integral by pairing $v,-v$.

\subsection{The reference discriminant}
For negative odd fundamental $D$ prime to 431 put $n=|D|$ and
$E_D=E_0^{(D)}$. Use all finite Euler factors and set
\begin{equation}\label{eq:ratio}
 R_D=\frac{\sqrt n\, L(E_D,1)}{\sqrt3\, L(E_{-3},1)} .
\end{equation}

\begin{proposition}[Theta normalization]\label{prop:theta}
The denominator is nonzero. If $(D/431)=-1$, then $R_D=c(n)^2$.
\end{proposition}
\begin{proof}
Put $K=\Q(\sqrt D)$ and $u_D=|\mathcal O_K^\times|/2$.
Apply \cite[Theorem 1.2]{CST} with the trivial class character
of conductor one. No prime divides both level and discriminant,
the exponent at 431 is one, and the nonsplit set is $431,\infty$.
By quadratic induction its $L$-function is the product for $E_0$
and $E_D$. The theorem makes $\sqrt n L(E_0,1)L(E_D,1)$ a fixed
positive multiple of $|P_D/u_D|^2$, where $P_D$ is the sum of
$f$ over the ideal classes of $K$ mapped to quaternionic classes
using a fixed optimal embedding.

We check precisely which sum occurs. A vector of norm $n$ in
\eqref{eq:form} gives an embedding by $\sqrt D\mapsto v$.
Writing $v=2a-\operatorname{tr}(a)$, its odd norm forces odd
trace, so $(1+v)/2$ is integral in $O_s$. Conversely every such
embedding gives a vector. Conjugation by $O_s^\times$ gives orbits
of size $w_s/u_D$ since the stabilizer consists of quadratic units.

There are two copies of the class group in the set of pairs of an
ideal class and an embedding modulo these units. Indeed fix a rational
embedding and write hats for finite adelic completions. By conjugacy
of embeddings the pairs are parametrized by
\[
 K^\times\backslash
 \{b\in\widehat B^\times:\ b^{-1}\widehat{\mathcal O}_K b
                       \subset\widehat O\}/\widehat O^\times .
\]
Locally at a split quaternion place the stable lattices are fractional
ideals of the maximal quadratic order, a single orbit under local
quadratic multiplication. At 431 the division order is unique and
quadratic multiplication has even quaternion valuation, giving two
orbits. In each orbit the local stabilizers are the quadratic units,
leaving the ordinary ideal class group. Precomposing with quadratic
conjugation interchanges the copies, since it is implemented at 431
by an odd-valuation element. It leaves the underlying ideal class
unchanged. The sums of $f$ are therefore equal. The factor $1/2$
removes this doubling and gives $c(n)=P_D/u_D$. This includes
$u_{-3}=3$. At $D=-3$ we have $c(3)=1$ and $(-3/431)=-1$.
Both reference values are nonzero and division proves the formula.
\end{proof}

\section{The Selmer graph and the moving prime}\label{sec:switch}

The arithmetic input about valuations is the following. Write
$\ell$ for $\Z_2$-length, assigning infinite groups infinite length,
and $v_2(0)=+\infty$.

\begin{theorem}[Ordinary comparison]\label{thm:ordinary}
For every negative odd fundamental $D$ prime to 431,
$R_D\in\Q$ and
\begin{equation}\label{eq:ord}
 v_2(R_D)=\ell\Sel_{2^\infty}(E_D/\Q)
              +\sum_{p\mid D}\dim_{\F}V^{\Fr_p}.
\end{equation}
\end{theorem}

We give the proof in Appendix~A. First we deduce the arithmetic
graph theorem. The twists have canonically the same two-torsion
module $V$, with no rational invariants. Kummer thus identifies
$\Sel_2(E_D)$ with $\Sel_{2^\infty}(E_D)[2]$. In particular the
two groups vanish together. At $D=-3$ the ratio is one and the
local summand is zero. Hence $\Sel_2(E_{-3})=0$.

\subsection{Changing a line}
At 3 the local $H^1$ of $V$ is zero by local duality and Euler
characteristic. The local Kummer conditions for $E_{-3}$ and $E_0$
agree everywhere else by \cite[Lemma 2.10]{MR}. At two the twist is
unramified and reduction good. At 431 the twist is unramified and
reduction multiplicative with discriminant valuation one. The real
discriminant is negative and all remaining primes are good and
unramified. Thus $\Sel_2(E_0)=0$. These same comparisons apply to
$D=-n_U$ outside $U$, including the optional factor 3.

For $p\in\PP$ the local space $H^1(\Q_p,V)$ has dimension two.
The unramified Kummer line $L_p$ identifies with
$V/(\Fr_p-1)V$. A ramified twist gives a transverse line $M_p$
by \cite[Lemma 2.11]{MR}. By \cite[Lemmas 5.2 and 5.4]{KMR}
both are totally singular for the same nondegenerate quadratic
plane. Their generators pair to one, so the sum of those generators
is nonsingular. Thus $M_p$ is unique, independently of the unit
part of the twisting parameter.

Switch the sole local condition at $p$ from $L_p$ to $M_p$.
The resulting Selmer group injects into $M_p$ by base vanishing.
Its dimension is odd by \cite[Theorem 3.9]{KMR}, since the distance
of the two Lagrangian conditions is one. Call its unique nonzero
class $a(p)$. It is ramified at $p$ and unramified at every other
odd good prime. For any finite $U$ these classes for $p\in U$
are independent, and they span the group relaxed at $U$. Indeed
subtracting them to kill each ramification leaves a base class.

Use the unique nonzero generators in $L_r\oplus M_r$ and write
\[
 \operatorname{loc}_r a(p)=(A_{rp},\mathbf1_{r=p}).
\]
The diagonal of $A$ is zero. Reciprocity for the local pairings
of $a(p),a(r)$ leaves only the terms at $p,r$, since elsewhere
both lie in the same Kummer subspace. Thus $A_{pr}=A_{rp}$.
For even $U$ the discriminant $-n_U$ is fundamental and inert at
431, since $(3/431)=1$ and $(-1/431)=-1$. Imposing $M_r$ for
$r\in U$ now gives
\[
 \Sel_2(E_{-n_U})\simeq\ker A[U],\qquad
 2v_2(c(n_U))=|U|+\ell\Sel_{2^\infty}(E_{-n_U}).
\]
The second equality uses \eqref{eq:ord} and the theta normalization.
Each transposition contributes one, and 3 contributes zero.
The length vanishes precisely for a nonsingular matrix. This proves
\eqref{eq:match}, including the case of a zero coefficient.

\subsection{Uniformity with prescribed residues}
Take $m$ old primes and set $K_0=\Q(V)$. Restrict their cocycles
to the absolute Galois group of $K_0$. The joint image is $V^m$.
Indeed $H^1(S_3,V)=0$ by inflation--restriction for the normal
group of order three, which has no invariants and order prime to two.
A proper joint image would be killed by a nonzero equivariant map
$V^m\to V$, since $V^m$ is a sum of simple modules.
The centralizer of $\operatorname{GL}_2(\F)$ consists of scalars.
Such a map would give a binary relation on restriction and hence
globally, contrary to independence. Compare \cite[Lemma 3.5]{MR}.

The cocycles together with the residual action therefore cut out
a finite extension $H/\Q$ with group $V^m\rtimes S_3$. For every
modulus $M$,
\[
 H\cap K_0(\zeta_M)=K_0 .
\]
Indeed the group of the intersection over $K_0$ is a quotient of
$V^m$ on which $S_3$ acts trivially, since the cyclotomic factor
is abelian. There is no nonzero such quotient. Take $M$ divisible
by $4\cdot431$ and the progression modulus. Every compatible pair
of a transposition $\sigma$ and a cyclotomic action has all $4^m$
lifts in the compositum. The compatibility on $K_0$ is just the
sign, since its maximal abelian subfield is $\Q(\sqrt{-431})$.
Projection to $V/(\sigma-1)V$ in each coordinate gives each bit
pattern $2^m$ times. Conjugation transports these coinvariants
isomorphically and preserves each bit. At unramified new primes
these are precisely the $L_q$ coordinates above. Chebotarev in
natural density \cite[Theorem 3.1]{Lenstra} applied to the resulting
unions of classes proves the asserted densities. This finishes
Theorem~\ref{thm:graph}.

\section{Several moving primes}\label{sec:matrices}

One moving vertex gives linear forms. With several moving vertices
we can force a matching to pair the two sides bijectively. This
reads all minors of a matrix at once. There is a distinction between
reading the minors and prescribing the Selmer dimensions. Edges
within the moving set are invisible to the former and can change
the latter.

\subsection{Minors and ranks}
Fix $m,r\ge1$. Choose distinct $p_1,\ldots,p_m$ in $\PP_1$ with
no edges among them by Theorem~\ref{thm:graph}. Take distinct
$q_1,\ldots,q_r$ in $\PP_3$. Write
\[
 M=(A_{p_iq_j})_{i,j},\qquad B=(A_{q_iq_j})_{i,j},\qquad
 U_{IJ}=\{p_i:i\in I\}\cup\{q_j:j\in J\}.
\]
In particular $M_{ij}=c(p_iq_j)/2\bmod2$. Each $q_j$ may be
restricted to its own fixed compatible reduced progression.

\begin{theorem}[Simultaneous minors]\label{thm:minors}
Every binary $m$ by $r$ matrix occurs as $M$. For every choice of
the primes we have, simultaneously for $|I|=|J|=s$,
\[
  2^{-s}c(n_{U_{IJ}})\equiv\det M[I,J]\pmod2 .
\]
The index is the product of the selected primes, multiplied by $3$
exactly when $s$ is even. Each prescribed $M$ has relative density
$2^{-mr}$ as the individual prime bounds tend to infinity independently.
Each prescribed pair $(M,B)$, with $B$ alternating, has iterated
relative density $2^{-mr-\binom r2}$ in any order.
\end{theorem}

\begin{proof}
Every selected fixed vertex must be matched to a moving vertex.
This exhausts the moving vertices, leaving exactly the permutation
expansion of the minor in characteristic two. Apply \eqref{eq:match},
including $c(3)=1$ for the empty minor.

For the densities count ordered distinct tuples with $q_j\le X_j$,
dividing by the number of such tuples in the prescribed prime classes.
For $M$ alone Theorem~\ref{thm:graph} gives the column proportions
$2^{-m}$ separately. Multiply counts and discard collisions, whose
proportion tends to zero since each list grows without bound.
For the iterated limit take $X_r\to\infty$ first, then
$X_{r-1}\to\infty$, and so on. With the earlier primes fixed, the
last column and its edges to those primes have relative density
$2^{-(m+r-1)}$. This limit is taken in a finite sum over prefixes,
with finitely many forbidden coincidences for each. Repeat down to
$2^{-m}$. Relabelling gives the same answer in every order.
\end{proof}

For $m\le r$, conditioning on full row rank gives the uniform law
on $\operatorname{Gr}(m,\F^r)$ by taking row spaces. Each space
has $|\operatorname{GL}_m(\F)|$ ordered bases. The maximal minors
are its Pl\"ucker coordinates, all read with the same normalization.
They are also the basis indicators of the column matroid. Conversely
a labelled rank-$m$ binary matroid determines its row space. Normalize
the columns of one basis to the identity. Each other entry is the
minor replacing one basis column, since the only nonzero scalar is
one. Thus each such matroid occurs with unconditioned density
$|\operatorname{GL}_m(\F)|2^{-mr}$, allowing loops and parallel
elements. Rank zero has just the empty basis. For a representation
with dependent rows one can equally read every column rank as the
largest order of a nonzero minor on those columns.

\begin{proposition}[Selmer dimensions]\label{prop:profiles}
Take $a=|I|$, $b=|J|$ with $a+b$ even, put $N=M[I,J]$,
$t=\operatorname{rank}N$, and $W=\ker N\subseteq\F^b$. Then
\[
 \dim_{\F}\Sel_2(E_{-n_{U_{IJ}}})
   =a+b-2t-\operatorname{rank}\big(B[J,J]|_{W\times W}\big).
\]
In particular, choosing $B=0$ realizes the entire profile
$a+b-2t$ of a prescribed matrix. For square submatrices this is
twice the corank.
\end{proposition}
\begin{proof}
Section~\ref{sec:switch} identifies this Selmer group with the
kernel of
$\left(\begin{smallmatrix}0&N\\N^{\mathsf T}&B[J,J]\end{smallmatrix}\right)$.
The second component $y$ of a kernel vector must belong to $W$.
The equation $N^{\mathsf T}x=B[J,J]y$ is soluble precisely when
$B[J,J]y$ annihilates $W$, since $\operatorname{im} N^{\mathsf T}=W^\perp$.
Thus the possible $y$ form the radical of the restricted form, and
the kernel of projection to $y$ has dimension $a-t$.
\end{proof}

One extra fixed vertex suffices to include odd $a+b$ as well.
Take $p_0\in\PP_1$ independent of the other fixed vertices and
require its entire row against the moving primes to vanish. Include
it in $U_{IJ}$ only for odd $a+b$. The enlarged kernel then has
one additional free coordinate, so subtract one from its dimension
to recover the same expression. Prescribing this zero row costs
a factor $2^{-r}$ in density.

\subsection{A repeated column}
For $(p_1,p_2)=(13,73)$ and $(q_1,q_2,q_3,q_4)=(31,43,67,131)$
direct counts give $B=0$ and
\[
 M=\begin{pmatrix}1&1&1&0\\1&0&1&1\end{pmatrix}.
\]
For $i<j$ put $n_{ij}=3\cdot13\cdot73\,q_iq_j$. The six values are
\[
\begin{array}{c|rrrrrr}
 ij&12&13&14&23&24&34\\ \hline
 c(n_{ij})&4&8&-52&-60&4&-4\\
 c(n_{ij})/4\bmod 2&1&0&1&1&1&1\\
 \dim_{\F}\Sel_2(E_{-n_{ij}})&0&2&0&0&0&0
\end{array}
\]
The repeated columns give the only dependent pair. Its coefficient
is nonzero but the normalized bit vanishes. Keeping the two fixed
primes and using just $7,47$ instead gives $M=0$ and
$c(3\cdot7\cdot47)=-2$. The moving block has rank two, giving
Selmer dimension two where the zero moving block would give four.

\subsection{A common bound for the moving primes}
The iterated argument fixes the preceding primes before applying
Chebotarev. We now show that the full pattern law also holds when
all $r$ bounds equal $X$. The extra input is cancellation for
one edge with both endpoints moving. We use the moment method of
Smith \cite[Proposition 5.5 and \S5.2]{SmithI}, giving the argument
here with a periodic sum over a fixed cubic field.

\begin{lemma}[Two moving vertices]\label{lem:edges}
For arbitrary real weights $|u_p|,|v_q|\le1$,
\[
 \left|\sum_{\substack{p,q\in\PP,\ p,q\le X\\p\ne q}}
             u_p v_q(-1)^{A_{pq}}\right|\ll X^{2-1/18}.
\]
\end{lemma}
\begin{proof}
Fix a transposition $\tau$ in $\operatorname{Gal}(K_0/\Q)$ and
identify its fixed field with $K=\Q(y)$, $y^3-y-8=0$.
The quotient map $\lambda:V\to V/(\tau-1)V\simeq\F$
is invariant under $G_K$. Thus for the cocycle $a(p)$ of
Section~\ref{sec:switch},
\[
  \chi_p(\sigma)=(-1)^{\lambda(a(p)(\sigma))},\qquad \sigma\in G_K,
\]
is a quadratic character independent of the representative.
For $q\ne p$ in $\PP$ let $\mathfrak q$ be the unique degree-one
prime of $K$ over $q$. Choosing a place above it gives residual
Frobenius $\tau$, so the unramified evaluation is
$\chi_p(\mathfrak q)=(-1)^{A_{pq}}$. For distinct $p,p'$ the
product $\chi_p\chi_{p'}$ is nontrivial already on $G_{K_0}$
by the joint image $V^2$ proved in Section~\ref{sec:switch}.

The field $K$ has class number one. Indeed the Minkowski bound
\cite[Theorem 4.3]{ANT} is $8\sqrt{431}/(9\pi)<6$.
The primes 3 and 5 are inert and the three primes above two
are generated by $(y^2-y-2)/2,(y^2-3y+2)/2,y-2$, respectively.
Each has norm two and the three ideals are distinct.
For each $\mathfrak q$ fix a generator $z_q$ positive at the real
place and of size $O(q^{1/3})$ at all embeddings. To do so multiply
by powers of the positive unit $13-6y$ of norm one until the real
size is comparable to $q^{1/3}$. The norm controls the complex size.

Put $D=8\cdot431$. The character $\chi_p$ is unramified away from
$2,431,p$ and infinity, by construction of $a(p)$. By Artin
reciprocity \cite[V, Theorems 3.5 and 5.3]{CFT}, its value on
a principal ideal with positive generator prime to $Dp$ depends
only on the generator modulo $Dp\mathcal O_K$. Indeed a quotient
congruent to one there is a local square at these finite places
by Hensel's lemma and positive at the real place. Reciprocity on
the principal id\`ele therefore gives trivial value on its ideal.
Use a positive lift of each unit residue and extend by zero on
nonunits to obtain a multiplicative periodic function $\psi_p$.
Then $\psi_p(z_p)=0$ and $\psi_p(z_q)=(-1)^{A_{pq}}$ for $q\ne p$.
For $p\ne p'$ the product $\psi_p\psi_{p'}$ sums to zero over a
complete period modulo $Dpp'\mathcal O_K$. Indeed the corresponding
ray character is nontrivial by surjectivity of the Artin map, and
every ideal prime to the modulus has a positive generator.

Write $S$ for the sum in the lemma. H\"older's inequality gives
\[
 |S|^9\le X^8\sum_p\left|\sum_q v_q\psi_p(z_q)\right|^9 .
\]
Choose signs $\epsilon_p$ to remove the absolute values on the
ninth powers. Group the expanded products by $z=z_{q_1}\cdots z_{q_9}$,
with combined weights $d_z$. Unique factorization of ideals gives
at most $9!$ ordered representations, so $\sum_z|d_z|^2\le9!X^9$.
All products lie in a box $\mathcal B$ of side $O(X^3)$ in a fixed
integral basis. Cauchy--Schwarz gives
\[
 |S|^{18}\ll X^{16}X^9
   \sum_{z\in\mathcal B}\left|\sum_p\epsilon_p\psi_p(z)\right|^2 .
\]
Diagonal terms cost $O(X^{10})$ in total. For each distinct pair
tile the box by complete cubes of side $Dpp'$ in integral coordinates.
Only the boundary contributes, at most $O(X^6 Dpp')=O(X^8)$
points per pair. The second moment is therefore $O(X^{10})$,
giving $|S|^{18}\ll X^{35}$.
\end{proof}

\begin{theorem}[Joint density]\label{thm:joint}
For fixed $m,r$ and the same progression restrictions, each pair
$(M,B)$ has relative density $2^{-mr-\binom r2}$ among ordered
distinct tuples with all $q_j\le X$ as $X\to\infty$.
Consequently $B=0$ has density $2^{-\binom r2}$, and conditional
on this event the matrix is uniform.
\end{theorem}
\begin{proof}
Test a nonconstant product of signs of distinct cross edges and
moving edges. With no moving edge, Theorem~\ref{thm:minors} gives
mean zero in the limit. Otherwise fix all variables except the
endpoints of one participating moving edge. The other factors
separate into two bounded weights. Include the progression
restrictions and exclusions of fixed primes in those weights.
Lemma~\ref{lem:edges} bounds the resulting sum by $O(X^{2-1/18})$
uniformly. Each prime list has size comparable to $X/\log X$ by
compatibility and the prime number theorem in progressions.
After averaging, the contribution is $O(X^{-1/18}\log^2 X)$.
Expanding the indicator of a prescribed pattern as a product of
half-sums of signs proves the formula.
\end{proof}

\subsection{Boolean formulas and nonlinear codes}

Take two fixed vertices and two moving vertices. Require just the
off-diagonal entries of $M$ to vanish, an event of relative
density $1/4$. The diagonal entries $x,y$ remain independent fair
bits in the limit. The two diagonal entries and the determinant
give
\[
 \left(\frac{c(p_1q_1)}2,\frac{c(p_2q_2)}2,
       \frac{c(3p_1p_2q_1q_2)}4\right)
 \equiv (x,y,xy)\pmod2 .
\]
Thus $000,010,100,111$ occur equally often. This set contains zero
and fails closure under addition.

For the rest of this section we allow a code to be any nonempty
subset of a binary cube. We condition $M$ on one nonempty affine
subspace and read a fixed list of square minors as in
Theorem~\ref{thm:minors}. A restriction of codimension $e$ has
relative density $2^{-e}$. On it the matrix is uniform in the limit,
with the same progressions and independently growing prime bounds.
There is no condition on $B$.

\begin{corollary}[Nonlinear universality]\label{cor:nonlinear}
For any map $f:\F^k\to\F^\ell$ there is such an affine restriction
with $k$ designated entries $x$ of $M$ free and uniform. For every
admitted tuple the readings give $f(x)$, one normalized coefficient
bit per coordinate. For a formula using binary AND, XOR, NOT and constants, a minor
of order $d+1$ suffices, where $d$ counts the AND gates.

The conditional relative density of a word $u$ is
$2^{-k}|f^{-1}(u)|$. In particular a code admits a uniform reading
in this model exactly when its size is a power of two.
\end{corollary}
\begin{proof}
We use the path construction of Valiant
\cite[Theorem 1 and Proposition 2]{Valiant} with affine entries.
In a directed acyclic graph with source $s$ and sink $t$, sum the
products of edge labels over paths from $s$ to $t$. A variable or
constant uses one edge. To add two formulas, identify their sources
and their sinks in otherwise disjoint graphs. To multiply, identify
the first sink with the second source. These operations give XOR
and AND. Negation adds an edge of weight one from source to sink.
Only multiplication adds an internal vertex beyond those of the
two subformulas, so there are $d+2$ vertices in all. Parallel edges
combine by adding their labels, which preserves affinity.

Let $D$ be the weighted adjacency matrix in topological order.
Then $I+D$ has determinant one, and
\[
 ((I+D)^{-1})_{st}=(I+D+D^2+\cdots)_{st}
\]
is the path sum. The series terminates. Deleting row $t$ and
column $s$ gives this sum as a determinant of order $d+1$, since
signs disappear over $\F$. Every Boolean function has a formula,
for instance the sum of the point indicators where it is one.

For an empty output list take $m=\max(1,k)$ and $r=1$.
Otherwise, for orders $s_1,\ldots,s_\ell$ take
$m=k+\sum_j s_j$ and $r=\max_j s_j$. Reserve the first $k$ entries in column one for $x$.
Give determinant $j$ its own $s_j$ fresh rows and the first
$s_j$ columns. Equate each entry in these rectangles to
its affine expression in $x$. All other entries are free. The
restriction has codimension $\sum_j s_j^2$, since every equation
solves for a different entry outside the input rows. It admits
equally many completions for every input, including unused bits.
Only affine relations among entries are tested, without
selecting a desired word. Theorem~\ref{thm:minors} gives the
pointwise readings and the fibre count.

For a code of size $2^k$ choose any bijection from $\F^k$,
including $k=0$ for a singleton. Conversely, equal fibres on any
affine subspace force the support size to divide its cardinality,
a power of two.
\end{proof}

A minor of order $s$ uses $2s$ selected primes and the extra
factor $3$ for even $s$. Its degree in affine input coordinates
is at most $s$,
even after reducing powers by $x_i^2=x_i$. Squarefree monomials
form a basis of the functions on a binary cube, since they span
the point indicators and have the right cardinality. Hence the
conjunction of $k\ge1$ bits requires order at least $k$, attained
by the diagonal matrix. This concerns evaluation on the given
inputs. The single bit $xy$ alone, for example, has frequency $1/4$
of being one. Uniformity in the example comes from retaining the
two inputs in the word.

\subsection{The cost of nonlinear codes}

Let $N=2^k$. Consider uniform realizations of all codes of $N$ words of
arbitrary finite length in the preceding model. Let $P_k$ be the
least total $m+r$ of fixed and moving primes sufficient in every
case. Let $S_k$ be the least upper bound on the largest minor order
when we allow any finite $m,r$. The affine space and readings may
depend on the code. Each density limit is
taken with its construction fixed.

\begin{theorem}[Worst-case costs]\label{thm:nonlinearcost}
As $k\to\infty$,
\[
 P_k=\Theta(N),\qquad S_k=\Theta\big(\sqrt{N/k}\big).
\]
The bound $O(\sqrt{N/k})$ on the largest minor order can be
attained with $\log_2(m+r)=O(\sqrt{Nk})$ and requires
$\log_2(m+r)=\Omega(\sqrt{Nk})$ in the worst case.
The upper bounds allow
the primes on the fixed side, the number of moving primes and
the restriction to be chosen before the code or its length.
\end{theorem}

\begin{proof}
Index $N$ words by the points of $\F^k$ and take as columns all
$2^N$ Boolean functions on these points. The resulting words are
distinct. Every other code of this size is obtained by selecting
and repeating columns after labelling its words. In any realization
of this particular code, different columns require different minors.
There are at most $2^{m+r}$ choices of row and column sets, giving
$P_k\ge N$.

Conversely, take the complete binary tree of depth $k\ge1$, with the
two edges at level $i$ labelled $1+x_i,x_i$. Direct edges away from
the root and join all leaves to one sink by edges of weight one.
Exactly one leaf is reached with nonzero weight. In the cofactor
construction of Corollary~\ref{cor:nonlinear}, deleting both the
row and the column of each unwanted leaf computes the indicator
of the retained leaves. Thus one matrix of order $2N-1$ gives all
the columns. As in the corollary we may reserve $k$ further rows
for the input bits. This proves $P_k=O(N)$.

For the lower bound on $S_k$ we must allow the realization of
the code of all truth tables to use more than $k$ free bits and
label the words in an arbitrary way. Compose it with a random affine map from $\F^k$
into the admitted space of matrices. Choose the image of zero
uniformly and the $k$ directions independently and uniformly in
the translation space. Distinct inputs have independent uniform
images, since their difference uses at least one random direction
and the translation is independent. The expected number of
unordered pairs giving the same word is $\binom N2/N$. Some map
therefore hits at least $N/2$ distinct words, since every repeated
occurrence costs at least one pair.

Choose one input for each word hit. All binary patterns on these
representatives occur among the columns. If the maximum order is
$s$, pad smaller matrices with identity blocks. Each column now
comes from an $s$ by $s$ matrix of affine forms in $k$ bits. There
are only $2^{(k+1)s^2}$ such matrices, so $(k+1)s^2\ge N/2$.

To bound $S_k$ from above we construct a small determinant for
any one column. We put affine coefficients between two families
of monomials, as in the polynomial construction of Boralevi et
al.\ \cite[Proposition 5.2]{Boralevi}. Splitting the $k$ variables
evenly would take about $2^{k/2}$ monomials on each side. We save
a factor of order $\sqrt{k}$ by moving about $\log_2 k$ variables
into the coefficients. The key is a change of coordinates on the
Boolean cube.

For $k\ge4$ put $t=\lfloor\log_2 k\rfloor-2$ and split the inputs
into $y,v,z$ of lengths $a,b,t$, where $a+b=k-t$ and $|a-b|\le1$.
List all $h=2^t-1-t$ squarefree monomials $M_i(z)$ of degree at
least two. We have $h\le k/4\le a$. Change coordinates by
\[
 w_i=y_i+M_i(z)\quad(i\le h),\qquad w_i=y_i\quad(i>h).
\]
This change is its own inverse. Writing $w_S=\prod_{i\in S}w_i$
and similarly for $v_T$, we claim that every function has the form
\[
             \sum_{S,T} w_S\,L_{ST}(y,v,z)\,v_T
\]
with affine $L_{ST}$. Expand in squarefree monomials in $w,v,z$.
A nonlinear $z$-factor $M_i$ can be replaced by $y_i+w_i$.
The first term goes into the affine coefficient and the second
replaces $S$ by $S\cup\{i\}$, since $w_i^2=w_i$. This identity
is only required on the cube.

Make a tree on the $2^a$ subsets rooted at the empty set. Each
nonempty $S$ has an incoming edge from $S\setminus\{i\}$ with
label $w_i$, where $i=\max S$. For $i\le h$ use a direct edge
labelled $y_i$ and a parallel path with fresh interior vertices
and successive labels the variables of $M_i$. The path sum to
$S$ is $w_S$. Only $2^h-1$ edges require this expansion, since
all their endpoints are subsets of the first $h$ indices.
Reverse the analogous tree on $b$ indices with labels $v_j$ so
the path from $T$ to its root has weight $v_T$. Join each left
$S$ to each right $T$ with label $L_{ST}$. Every path between
the roots crosses once. All edge labels are affine in the original
inputs. The cofactor has order at most
\[
  2^a+2^b+t2^h=O(2^{(k-t)/2})=O(\sqrt{N/k}),
\]
since $t2^h\le t2^{k/4}$ and $k/8<2^t\le k/4$. Thus $w$ occurs
only in the path sums. The conditions on the primes remain affine.

Finally pad these determinants to one order $s=O(\sqrt{N/k})$.
Use $s$ moving primes and include $s$ copies of every possible
row of $s$ affine forms, with $k$ extra rows for the inputs.
This gives $m=k+s2^{(k+1)s}$. Selecting rows realizes each matrix
up to a harmless permutation, even with repeated rows. Conversely
there are at most $(m+r+1)^{2s}$ minors of order at most $s$,
by listing the two index sets with padding. The required $2^N$
columns force $\log_2(m+r+1)\ge N/(2s)$, proving the tradeoff.
\end{proof}

Since an order-$s$ reading uses $2s$ or $2s+1$ factors, the
optimal worst-case factor count also has order $\sqrt{N/k}$.
The construction can have very small selection density. These
bounds imply no control of prime heights or saving in running time.

\subsection{The Nordstrom--Robinson code}

There is an economical alternative to a truth table when the code
comes from arithmetic modulo four. Write a generator column as
$g=a+2b$ and the message as $x+2y$, with binary vectors of the
same length. Use the Gray map
$\phi(u+2v)=(v,v+u)$, keeping the two bits of each symbol together.
The inner product modulo four has digits
\begin{equation}\label{eq:carry}
 u=a\cdot x,\qquad v=L+\sum_{i<j}a_i a_j x_i x_j,\qquad
 L=a\cdot y+b\cdot x .
\end{equation}
Indeed, among $h$ unit summands the carry is
$\lfloor h/2\rfloor\equiv\binom h2\bmod2$. For three summands it
costs just one product, since
\[
  x_i x_j+x_i x_l+x_j x_l=(x_i+x_j)(x_i+x_l)+x_i.
\]

For the octacode use the systematic generator $[I_4\mid A]$ over
$\Z/4\Z$ with
\[
 A=\begin{pmatrix}
 3&1&2&1\\1&2&3&1\\3&3&3&2\\2&3&1&1
 \end{pmatrix}.
\]
This is the first matrix of \cite[(51), Theorem 12]{HKCSS}
after row reduction. Its Gray image is the Nordstrom--Robinson
code. Each column of $A$ has three odd entries. The four triples
allow us to share both factors of the products.

\begin{proposition}[Sixteen readings]\label{prop:octacode}
The Nordstrom--Robinson code admits uniform readings with eight
fixed and three moving primes, or six fixed and four moving primes.
Both restrictions have relative density $2^{-15}$. The maximum
of five prime factors per index is optimal in the affine minor
model. The code has the maximum possible size $256$ at binary
length $16$ and distance six. A linear code has size at most $128$
at these parameters.
\end{proposition}

\begin{proof}
Subscript $u,L$ in \eqref{eq:carry} by the column number in
$[I_4\mid A]$. Put
\begin{gather*}
 U=x_1+x_2,\quad V=x_3+x_4,\quad D=x_1+x_3,\quad E=x_2+x_4,\\
 (R_5,R_6,R_7,R_8)=(L_5+x_1,L_6+x_3,L_7+x_4,L_8+x_2).
\end{gather*}
Prescribe the upper left block of $M$ to be
\[
 \begin{pmatrix}
 1&U&V\\
 D&R_5&R_6\\
 D&R_5+u_5&R_6+u_6\\
 E&R_8&R_7\\
 E&R_8+u_8&R_7+u_7
 \end{pmatrix}.
\]
Pair row one with each other row and column one with either
other column. The eight determinants give the last four Gray
pairs, since $DU,DV,EV,EU$ supply their products in order.
Place the first four Gray pairs $(y_i,y_i+x_i)$ in the remaining
three rows in row order, or down column four and then in the
first two positions of row six. In either case one cell is free.
The eight systematic entries recover the input, so imposing
the displayed block costs exactly fifteen affine equations.
Theorem~\ref{thm:minors} gives the claimed density and equal
conditional masses $1/256$.

For completeness, the distance and the comparisons can be checked
directly. The Gray distance is Lee distance, as one sees on the
cycle $0,1,2,3$. Thus it suffices to measure weights from zero.
With $(w(0),\ldots,w(3))=(0,1,2,1)$ and weights added over coordinates,
the finite sum is
\[
 \sum_{z\in\{0,1,2,3\}^4} T^{w(z)+w(zA\bmod4)}
   =1+112T^6+30T^8+112T^{10}+T^{16}.
\]
If a binary linear code had dimension eight and distance $d\ge6$,
delete the support of a minimum word. The kernel consists of zero
and that word by minimality. In each remaining nonzero coset one
lift has at most $d/2$ ones in the deleted positions. The image
therefore has dimension seven and distance at least three. Padding
to length ten contradicts disjointness of the radius-one balls,
since $128\cdot11>2^{10}$. This also excludes higher dimensions
by taking a subspace. The Gray image contains zero, so it cannot
be affine. Readings with fewer than five factors have order at
most one and always give an affine image.

For arbitrary codes we give a short Delsarte bound
(cf.\ \cite[Section II, Table I]{CZ}). Replace the last bit by the parity of the first fifteen.
No distance falls below six, since distances decrease by at most
one and become even. For two words put $X=16-2d$ at distance $d$.
Write $K_j$ for the elementary symmetric function of degree $j$
in the sixteen signs $(-1)^{z_i+z'_i}$, whose sum is $X$. Expanding,
\[
 (X+16)X(X^2-16)=480+480K_1+144K_2+96K_3+24K_4 .
\]
Each $K_j$ sums to a sum of squares over ordered pairs, one square
per $j$-subset of positions. The left side is nonpositive at every
allowed off-diagonal value $4,0,-4,-8,-12,-16$. With $B$ words
we obtain $480B^2\le32\cdot16\cdot240B$, proving $B\le256$.
\end{proof}

With six fixed primes, take
$(13,181,241,401,557,577)$. The moving tuple $(103,83,107,599)$
gives message $(1,0,1,0)$. In Gray order the signed coefficients are
\[
 (-12,2,0,0,-24,2,4,20,\quad44,20,-32,40,-48,-212,44,0).
\]
Divide the first eight by two and the last eight by four, then
reduce modulo two to get $0100010011000110$.

For three moving primes use the eight by three array.
Choose the eight fixed primes to be $(13,241,401,557,577,853,1249,1553)$. For each message set the
spare entry to zero and read the columns in order.
For each column take the least unused $q\in\PP_3$ with that
column of adjacencies, starting afresh for each message.
All 256 tuples use $q\le47287$. Transpose the array and repeat
with fixed primes $(17,313,233)$. Now $q\le947$ suffices for
all eight moving primes. The supplement checks every output
of this last construction directly. The spare entry stays free in the density assertion.

\subsection{Gray images and their costs}

A large generator can still give small minors if very few entries
in each column are odd. Conversely the number of odd entries will
give an exact lower bound when the input digits are specified.
Here we require each matrix entry to be affine in the independent
binary digits of the message, with optional extra free bits, and
the readings to agree on every input. An affine parametrization
always gives a valid restriction on $M$. Its image is affine and
all fibres have equal size, even if some input digits are redundant.

For the family applications take odd $d\ge3$, $n=2^d$ and $k=d+1$.
Let $H$ be any $k$ by $n$ matrix over $\Z/4\Z$ whose columns
reduce to $(1,t)$, once each for $t\in\F^d$. Consider its row
code and its orthogonal code $\ker H$. The standard Kerdock
generator \cite[(49), Theorems 10, 14 and 15]{HKCSS} has this
form, since the nonzero field elements run through the powers
of a primitive element. For this generator the two Gray images are the Kerdock and
Preparata-like codes. For $d\ge5$ the latter is distinct from
the original Preparata code. We use only the indicated residues
for the cost bounds, without attributing the classical distances
to arbitrary lifts.

\begin{theorem}[Costs of Gray readings]\label{thm:gray}
For any quaternary generator with independent uniform message
symbols, its binary Gray image is read uniformly. For a column
with $w$ odd entries the least minor order for either bit on
these digits is
\[
                       1+\lfloor w/2\rfloor .
\]
For the two codes defined by $H$, minimize the largest order over
all free generator bases. For the row code the minimum is $k/2$.
For the orthogonal code it is two at $d=3$ and three for $d\ge5$.
In particular six factors suffice throughout the orthogonal family.

Optimizing the total number of fixed and moving primes separately
gives orders of growth $\Theta(d)$ for the row code and
$\Theta(\sqrt n)$ for the orthogonal code. These total-count lower
bounds allow arbitrary uniform labellings.
\end{theorem}

\begin{proof}
Uniform symbols map uniformly to the quaternary code by the
equal sizes of the kernel cosets. The Gray map is bijective. To compute
the sum of pair products in \eqref{eq:carry}, start with one
variable if $w$ is odd and none otherwise. Append the remaining
variables in pairs $p,q$. If $P$ is the sum of those already
present, the increment is
\[
               pq+(p+q)P=(p+q)(P+p)+p .
\]
With $h=\lfloor w/2\rfloor$ this writes either output as
$L'+\sum_{i=1}^h U_i V_i$ with affine forms. It equals
\[
           \det\begin{pmatrix} I_h& U\\ V^{\mathsf T}& L'\end{pmatrix}.
\]
Use two choices of the last row, differing by $u$ in the last
entry, for the two bits. Thus a symbol of order $s=h+1$ fits in
an $(s+1)$ by $s$ rectangle. Disjoint rectangles can share the
same column positions on separate rows. Theorem~\ref{thm:minors}
now gives all readings with at most $\max s$ moving primes.

For sharpness take $w>0$. On the $w$ active low digits the
polar form of the quadratic part has matrix $I+J$ with $J$ all
ones. It has rank $2h$, since its kernel consists of constants
when $w$ is odd and is zero otherwise. The high-digit linear part
is nonzero, so one independent coordinate $Z$ absorbs all linear
terms, leaving $Z+Q$ with $Q$ quadratic on the other coordinates.
On an affine subspace of zeros, projection away from $Z$ is
injective. The projected directions are totally isotropic for
the polar form by taking second differences. They have codimension
at least $h$ in the projection space, by quotienting out the
radical and using the dimension bound for an isotropic space
in dimension $2h$. Thus the affine space has codimension at least
$h+1$ in the original space. Now use the kernel argument of
\cite[Lemma 3.9]{Kumar}. At any zero of an order-$s$
determinant fix a nonzero right kernel vector $v$. The
equations $M[I,J]v=0$ give an affine space of zeros of codimension
at most $s$. This argument needs only equality of functions on the cube.
For $w=0$ the output is linear and vanishes at zero, whereas the
empty minor is one.

\smallskip\noindent\emph{The row code.}
A unit pivot minor exists since the residue columns span.
In any free basis the residue columns form a hyperplane
$\lambda(a)=1$ in $\F^k$. This contains a vector of weight at
least $k-1$, by changing at most one bit of the all-ones vector.
Conversely make a pivot submatrix the identity. Then $\lambda$
is the sum of the coordinates, so all weights are odd and at
most $k-1$. This proves the order assertion.

For a small total pool use the path formula in the proof of
Corollary~\ref{cor:nonlinear}. Between source $s$ and sink $t$
place three groups of $k$ vertices $A_i,B_i,C_i$. The only edges
and their labels are
\[
 s\xrightarrow{x_i} A_i,\quad A_i\xrightarrow{x_j} B_j\ (i<j),\quad
 s\xrightarrow{y_i} B_i,\quad B_i\xrightarrow{1} t,\quad
 s\xrightarrow{x_i} C_i,\quad C_i\xrightarrow{1} t .
\]
For the bit $v+\epsilon u$, retain $A_i,B_i$ where $a_i=1$
and $C_i$ where $b_i+\epsilon a_i=1$. The sum of path weights is
exactly \eqref{eq:carry} with $\epsilon u$ added. All readings
are minors of the same $(3k+1)$-square matrix obtained by deleting
the sink row and source column from identity plus adjacency.
Omit both the row and column of every discarded vertex.
Conversely the $2n$ bits are distinct as functions on the code.
Different columns have different high-digit linear parts and
the two bits in one column differ by a nonzero form. A pool of
$P$ primes gives at most $2^P$ choices of a minor.

\smallskip\noindent\emph{The orthogonal code.}
Solving on the same pivot columns gives a free module of rank
$n-k$ reducing onto the binary space
\[
 \mathcal H_d=\{z:\ \sum_t z_t=0,\ \sum_t z_t t=0\}.
\]
Any binary basis lifts to a free basis, since its matrix in the
free coordinates is invertible modulo two and hence modulo four.
Every nonzero binary row has weight at least four. Thus the
column weights sum to at least $4(n-k)$, exceeding $3n$ for
$d\ge5$. At $d=3$ the residue space equals the row space of
the binary check matrix by orthogonality and dimension, so the
row-code argument applies.

We construct a basis of $\mathcal H_d$ of weight-four rows with
each point used at most four times. Give every point four copies
and spend one per occurrence. Maintain the unused copies in two
lists of $d+1$ pairs each, with the differences in each list
spanning $\F^d$. At $d=1$ the basis is empty and each list has
two copies of the pair $(0,1)$.

Duplicate the construction in both halves of $\F^{d+1}$. In
the first list choose $d$ pairs with independent differences,
the same in each half. For each chosen pair take its two endpoints in each
half to form a four-point row. These rows satisfy
both checks. The sum of the point labels in the first half
vanishes on the old rows and gives the $d$ independent differences
on the new rows. Hence the rows are independent, and their count
$2(2^d-d-1)+d$ is the dimension required. One unused pair
$(p,q)$ from the first list remains in each half. Re-pair its
four copies vertically, joining the two copies of $p$ and the
two of $q$. Append one vertical pair to each copy of the second
list. The differences in each new list now span all $d+1$ directions.
This proves the induction and the order bound.

Finally, place one four by three rectangle per symbol in a
$\lceil\sqrt n\rceil$ by $\lceil\sqrt n\rceil$ array of rectangles.
This gives the total bound while retaining the small minors.
Conversely an $m$ by $r$ matrix must have $mr\ge2(n-k)$ to
produce all $4^{n-k}$ words, so $m+r\ge2\sqrt{2(n-k)}$.
\end{proof}

The order lower bounds for the two families concern the stated
message digits. Minimizing over all bijections onto the words
is a different question. None of these changes of representation
alters the distances within a given code.

\subsection{From a word to groups of twists}

A zero determinant detects a nonzero Selmer group. To know its
dimension we need a little more. Suppose each selected square
$N_i$ of order $s_i\ge1$ has a specified cell whose complementary
minor is one on the whole affine restriction. Thus deleting the
cell's row and column leaves an invertible matrix. For the joint
law below we also ask that the cell lie in no other selected square.
This second condition will separate the pairings even when the
twists share primes.

Write $n_i$ for the index of the square and $b_i=\det N_i$.
Put $X(D)=\operatorname{Sha}(E_D/\Q)[2^\infty]$ and
$G_r=(\Z/2^r\Z)^2$ for $r\ge0$, with $G_0=0$.
After fixing the original primes, call a positive squarefree
integer $a$ admissible if all its primes are odd, good for all
$E_{-n_i}$ and act as three-cycles on $V$, and $a$ is locally
square at two and at every bad prime of the list.

\begin{theorem}[Selmer dimensions and complete two-primary groups]\label{thm:sha}
Under the complementary minor condition alone, for every tuple
of the original primes,
\[
 \dim_{\F}\Sel_2(E_{-n_i})=2(1-b_i).
\]
For $c(n_i)\ne0$ the rank is zero and
$X(-n_i)\simeq G_{v_2(c(n_i))-s_i}$. Neither assertion restricts
the moving edges.

Suppose also that the specified cells lie in no other selected
square. Fix the tuple and vary one common admissible $a$ in
increasing order. The dimensions persist. With relative density
one all ranks are zero and the groups $X(-an_i)$ have the following
joint law. A one gives the trivial group. At the zeros the
groups are independently $G_{r_i}$ with
\[
  \Pr(r_i=j)=2^{-j}\quad(j\ge1),\qquad v_2(c(an_i))=s_i+r_i,
\]
where $r_i=0$ at the ones. For a prescribed finite tuple of
exponents the same relative density $2^{-\sum_i r_i}$ holds
among products of exactly $h$ primes for any fixed
$h\ge\max(1,\max_i r_i)$.
\end{theorem}

\begin{proof}
The corank of $N_i$ is $1-b_i$. An alternating form on a space
of dimension at most one vanishes. Proposition~\ref{prop:profiles}
therefore gives the first assertion, with the bits of
Theorem~\ref{thm:minors}. The path cofactors of
Corollary~\ref{cor:nonlinear} meet both conditions when given
separate rows. Deleting the source row and sink column leaves a unit
triangular matrix on the internal vertices. For
Proposition~\ref{prop:octacode} use the entry opposite the pivot
in each two by two square, or the whole entry for a singleton.
In the rectangles of Theorem~\ref{thm:gray} use the last entry
of each output row. The smaller total pool using shared paths
still has unit complementary minors, but the source and sink
cell is shared.

For the length formula we may already include $a$, allowing
$a=1$. The product $a$ is coprime to every $n_i$ since the
primes dividing $n_i$ are bad for its twist. It is $1\bmod8$,
and $(a/431)=1$ by the sign character of the two-division field.
Thus $-an_i$ is again an odd negative fundamental discriminant
inert at 431. Each added three-cycle contributes zero to the local
sum. Proposition~\ref{prop:theta} and Theorem~\ref{thm:ordinary}
give
\[
 \ell\Sel_{2^\infty}(E_{-an_i}/\Q)=2v_2(c(an_i))-2s_i .
\]
Finite length forces rank zero by Kummer and identifies this
Selmer group with $X(-an_i)$. Its Cassels--Tate pairing is
perfect and alternating \cite[Corollary 7]{PS}, since the origin
gives a rational theta divisor and the two-primary divisible part
vanishes. Thus it has cyclic factors in equal pairs. Indeed a maximal-order element pairs with an
element of the same order to a value of that order. Split off
this nondegenerate pair and iterate. For dimension zero or two
on the subgroup killed by two, the length therefore determines
the group. This proves the assertion at $a=1$.

Here are the precise inputs for the joint assertion from
\cite[Vol.~IV, Theorems G and H and the lifting rule before G]{Book}.
Take a fixed finite nonempty list of elliptic curves over $\Q$
with a common Weil-pairing preserving marking of their two-torsion
of image $S_3$. Use the above admissibility condition for this
list, with local squareness imposed on the product. Write
$S_i$ for the original marked two-Selmer spaces. Theorem G keeps
them fixed. If the exterior squares inject jointly into the
exterior square of their sum, the first pairings are independent
uniform alternating forms. More precisely G gives a translate of
the restrictions of a uniform functional on the sum of the
exterior squares, which gives this product law under injectivity.

For the twists put $D_{i,j}=\Sel_{2^j}$ and
$F_{i,j}=2^{j-1}D_{i,j}\subseteq S_i$. On $F_{i,j}$ pair a lift
in $D_{i,j}$ against the second argument by Cassels--Tate on
their images in $\operatorname{Sha}$. The lifting rule gives an
alternating form with radical $F_{i,j+1}$. Theorem H gives
independent uniform alternating forms at each fixed step $j\ge2$
conditional on any positive-density earlier history under the same
injectivity hypothesis. These assertions are relative to maximum
conductor order, also for exactly $h$ prime factors through step
$h$. In our family each conductor is multiplied by $a^2$, so the
ordering is precisely by $a$.

The original twists have the required common marking since
twisting acts trivially on $V$ and preserves the Weil pairing.
The kernel
identification in Section~\ref{sec:switch} uses the same classes
in $H^1(\Q,V)$, independent by ramification. Extend the kernel
vectors by zero off the selected vertices. For $b_i=0$ a basis
of the plane $S_i$ in fixed and moving coordinates has the form
\[
      (l,0),\quad (z,r),\qquad
      N_i^{\mathsf T}l=0,\quad N_i r=0,\quad
      N_i^{\mathsf T}z=B[J_i,J_i]r ,
\]
where $J_i$ is the moving column set and $l,r$ are nonzero.
Solubility follows from $r^{\mathsf T}B[J_i,J_i]r=0$.
The coordinates of $l$ and $r$ at the specified row and column
are both one, by invertibility after deletion. Thus the exterior
product of the basis vectors has coefficient one on that pair
of vertices. Every other plane has coefficient zero there.
Consequently
\[
 \bigoplus_i\bigwedge^2 S_i\longrightarrow
             \bigwedge^2\Big(\sum_i S_i\Big)
 \quad\text{is injective}.
\]

On a plane there is therefore one fair bit at each step
until the first one. A first one at step $j$ kills the radical.
Rational points modulo two lift at every step, so the rank is
zero. An element of order $2^{j+1}$ in the direct limit would
give a nonzero element of $F_{i,j+1}$. Hence the group is killed
by $2^j$, and $F_{i,j}$ of dimension two forces both factors to
have order $2^j$. Thus the prescribed stopping
times have the stated product mass. In the unrestricted count
the upper density of at least one plane still surviving after $h$
steps is at most $\#\{i:b_i=0\}2^{-h}$. This proves the density-one
assertion without assuming finiteness in advance.
\end{proof}

For the Nordstrom--Robinson readings the original restriction
therefore gives 256 dimension profiles, each of conditional mass
$1/256$. For instance the eleventh bit of the six by four example
uses
\[
  77797239=3\cdot13\cdot181\cdot103\cdot107,\qquad
  N_{11}=\begin{pmatrix}1&1\\0&0\end{pmatrix},\qquad
  c(77797239)=-32 .
\]
The dimension is two and the length is $2\cdot5-4=6$, giving
$X(-77797239)\simeq(\Z/8\Z)^2$.

The original affine equations alone do not set the heights.
For a finite illustration without extra factors take the three
by eight array with fixed primes $(13,73,137)$. For every message
there is a tuple with moving primes at most $4999$ for which
all sixteen ranks vanish and $X(-n_i)\simeq G_{1-b_i}$ throughout.
The supplement verifies this by the additional tests
$2^{s_i+2}\nmid c(n_i)$. This search gives no frequency assertion.

There is also a way to require a prescribed height at the zeros
without biasing the word. In the iterated law count $a$ first for
each fixed tuple, then take the original prime limits. Asking for
height $j\ge1$ at every zero would weight a word with $z$ zeros
by $2^{-jz}$. Instead include the complement of each bit. Duplicate
its specified row on a fresh row and toggle the specified cell.
The complementary minor is one, so this adds one to the determinant.
The new cell in each copy and the original specified cells still
belong to just one square each. These added row conditions are
affine and have the same number of completions at every input.
Now exactly one of each pair of bits is zero. For $\ell$ original
readings the event that every pair gives one trivial group and
one $G_j$, in either order, has relative density $2^{-j\ell}$
for every input. Hence the conditional law of the input is unchanged.
This works even with exactly $j$ auxiliary factors. It gives no
uniform error estimate as the original primes grow.

\section{Codes in the next bit}\label{sec:next}

Suppose the bit in \eqref{eq:bit} is identically zero. Can the
next bit carry a whole code? For such an odd set $S$ put
\[
 d_S(q)=\frac{c(q\prod_{p\in S}p)}{2^{(|S|+3)/2}}\pmod2 .
\]
The condition is on each coordinate for every $q\in\PP_3$.
We still read a single coefficient. In particular there is no
subtraction of a value at another prime.

\begin{theorem}[Uniform words in the next bit]\label{thm:next}
For each $h\ge2$ there is a pool of $h+2+m(h,2)$ primes in
$\PP_1$ with two distinguished vertices $a,b$. Every binary
linear code $C$ of dimension at most $h$ can be read by the
$d_S$, using exactly $2h+2$ factors per index. The outputs
belong to $C$ for every $q\in\PP_3$. They are uniform on $C$
when $q$ meets at least one of $a,b$, a set of relative density
$3/4$. On all of $\PP_3$ the law is
\[
                 \tfrac78\,\mathrm{Unif}(C)+\tfrac18\,\delta_0 .
\]
Both laws persist in every compatible fixed reduced progression.

For any pool, a single such bit is either identically zero or
equal to one with frequency $7/16$. For the code $(x,y,x+y)$ no selection
by the adjacency row and fixed congruences giving uniform words
can have relative density greater than $3/4$.
\end{theorem}

For example, at $h=2$ take four pairwise nonadjacent vertices
$a,b,u,v$. Three further vertices have neighbourhoods $\{v\}$,
$\{u\}$ and $\{u,v\}$ on these four. The arithmetic choice of these
last primes matters. Use the four vertices together with each
of the three in turn and $q$. The tests $c(n)\equiv16\bmod32$
will give $x,y,x+y$. The two edges tested to select the uniform
law can themselves be read from $c(aq)/2,c(bq)/2$.

\subsection{The form on a surviving plane}

Identify the vertex space with the span of the classes $a(p)$
in Section~\ref{sec:switch}. For any vertex set $U$ use the twist
by $D_U=\prod_{p\in U}((-1/p)p)$, where $(-1/p)$ is the Legendre
symbol. Its two-Selmer space is $\ker A[U]$ for either parity
of $|U|$. Indeed $D_U$ is an odd fundamental discriminant
or $1$, and the local line argument works without any condition
on the sign or the parity of the number of switches. Write $B_U$
for the Cassels--Tate pairing on this space, pulled back from
the Tate--Shafarevich group and valued in
$\tfrac12\Z/\Z=\F$. It is alternating for an elliptic curve
\cite[Corollary 7]{PS}, and its radical is $2\Sel_4$ by
\cite[Theorem 1.3 and Example 1.4]{MSct}.

For $U=S\cup\{q\}$ write $z$ for the adjacency functional of
$q$ on the old vertices and $K=\ker A[S]$. Since the first
bit always vanishes, $\dim K\ge3$ by the simplex test and the uniform row law.
When $z|_K\ne0$, the bordered matrix has kernel $K\cap\ker z$
with zero new coordinate. Indeed pairing the old equations with
a vector of $K$ detected by $z$ kills the new coordinate.
When $z|_K=0$, the border column is in the image of $A[S]$,
so alternation gives nullity $\dim K+1$.

By Section~\ref{sec:switch}, $d_S=1$ precisely when the
two-primary Selmer length is two. A kernel of dimension at least
four forces zero. On a plane $d_S$ is the value of $B_U$ on
any basis. In fact the two-primary Selmer group has this plane
as its subgroup killed by two, and its subgroup killed by four
is $\Sel_4$ by Kummer and absence of rational two-torsion.
Thus length two is equivalent to zero radical, even allowing
infinite length.

\subsection{Varying a vertex}

We give the pairing argument since new primes here have a
fixed line on $V$. The fixed-point-free hypothesis of
\cite[Proposition 3.3]{Morgan} fails. We use its cochain
calculation on classes vanishing locally at the varying primes.

\begin{lemma}[First pairings in a row]\label{lem:rowform}
Fix old vertices and a row $z$ for a new prime $t$ in either
$\PP_i$. For old subsets $S_j$ put $R_j=\ker A[S_j]\cap\ker z$.
These classes belong to the two-Selmer spaces after adjoining
$t$. In each compatible progression fixing the residues modulo
$8\cdot431$ and the old primes, the restrictions of
$B_{S_j\cup\{t\}}$ to $R_j$ are uniform on a translate of
the restrictions of one arbitrary alternating form on $\sum R_j$.
In particular on a single space the law is uniform, also without
the congruence restrictions.
\end{lemma}

\begin{proof}
Write $e$ for the additive Weil pairing. For a pair of classes
$x,y$ in one $R_j$ choose cocycles linearly on $\sum R_j$.
Choose a continuous cochain $\gamma_{xy}$ with
\[
 d\gamma_{xy}(g,h)=e(x(g),g y(h)).
\]
It exists by local Kummer isotropy and injectivity of Brauer
localization. Make it unramified outside $2,431$ and the old
vertices. At any further odd prime the restriction to inertia
is a character. If nonzero subtract the character of the square
root of that prime. This removes its inertia without introducing
other odd ramification. The coboundary equation gives descent
there and only finitely many adjustments are needed.

For clarity recall the comparison for two quadratic twists
differing by a character $\chi$. On common classes the sum of
the two forms is the pairing for the diagonal and sum sequence
\[
  0\longrightarrow V\xrightarrow{\ i\ }
   \operatorname{Ind}_{\ker\chi}^{G_{\Q}} V
   \longrightarrow V\longrightarrow0
\]
with sum, induced Kummer and intersection local conditions,
respectively \cite[\S8.2, (8.2)--(8.4)]{MSfield}.
The induced condition is Kummer over the quadratic extension
by Shapiro \cite[Example 4.6]{MSfield}. In geometric coordinates
the lift $f=(x,0)$ has $df=i(\chi\cup x)$. With a local
cocycle lift $f_v$ satisfying that condition, the contribution is
\[
 \operatorname{inv}_v\big(
       i^{-1}(f-f_v)\cup_e y+\chi\cup\gamma_{xy}\big).
\]
Here the correction has differential $\chi\cup(x\cup_e y)$.
This is \cite[Definition 3.2]{MSct}, as in
\cite[(3.5)--(3.6)]{Morgan}. At split places take $f_v=f$.
At good odd unramified places lift the value of $x$ on
Frobenius through the sum map to define an unramified cocycle
$f_v$. It satisfies the induced Kummer condition. When $\gamma_{xy}$
is unramified there, the whole local two-cocycle factors through
the residue group and has zero invariant.

Compare $t$ with a fixed $t_0$ in the same row and progression,
using the character of $tt_0$. All old places including two
and infinity split. At $t,t_0$ both inputs vanish locally by
the row condition. Write $x=dP$ locally and use $f_v=d(P,0)$,
whose class is zero even at the bad prime of the reference twist.
The difference is $i(\chi\cup P)$, giving the cup of $\chi$
with the unramified character $\gamma_{xy}+e(P,y)$.
Thus the change is the sum at the two Frobenius elements of
\[
 \psi_{xy}(\sigma)=\gamma_{xy}(\sigma)+e(P,y(\sigma)),
                 \qquad (\sigma-1)P=x(\sigma).
\]
The choice of $P$ is immaterial as $y(\sigma)\in(\sigma-1)V$.
This is a class function on the stated locus. Under conjugation
by $g$ replace $P$ by $gP+x(g)$, and the coboundary equation
cancels the change of the second term.

For any relation $\sum x_j\wedge y_j=0$ the tensor sum is a
sum of squares $w\otimes w$. The invariant quadratic form $Q$
equal to one off zero on $V$ polarizes to $e$. A primitive
for a square is $Q(w(g))$, and $e(P,(\sigma-1)P)=Q((\sigma-1)P)$.
Choose the local solutions linearly. The primitives on the two
sides of the tensor identity differ in sum by a quadratic
character unramified outside the old places. Its two Frobenius
values agree by the congruences. Hence the changes respect
every wedge relation.

Conversely, for $g,h$ fixing $V$ the commutator kills every
old cocycle and every cyclotomic label. The coboundary equation
gives
\[
 \gamma_{xy}([g,h])=e(x(g),y(h))+e(x(h),y(g)).
\]
The evaluation argument of Section~\ref{sec:switch} allows the
two evaluations on $\sum R_j$ to be arbitrary linear maps to
$V$. Taking values on two complementary lines realizes all
decomposable dual wedges. Multiplying Frobenius by the commutator
fixes the row and adds that wedge to the evaluations of $\psi$.
These translations span all alternating forms. All data factor
through one finite Galois quotient by continuity. Multiplication
permutes its elements, and the conditions and values are
conjugacy invariant. Chebotarev gives equal frequencies.
\end{proof}

\subsection{Choosing the fixed primes}

A translate of a code need not be the code. We choose the
auxiliary primes so that all forms used in a word are
restrictions of one actual pairing.

\begin{lemma}[Preserving a pairing]\label{lem:keepform}
Let $X$ be a set of pairwise nonadjacent fixed vertices in
$\PP_1$, also denoting its vertex space by $X$. For any finite
list of linear forms $\lambda_i$ on $X$ one can choose distinct
auxiliary vertices $p_i\in\PP_1$ with these rows on $X$ and
no edges among themselves. For every $q\in\PP_3$ and every subset
$I$ of the list, the form on $X\cup\{q\}\cup\{p_i:i\in I\}$
agrees with $B_{X\cup\{q\}}$ on
\[
             X\cap\ker z\cap\bigcap_{i\in I}\ker\lambda_i ,
\]
where $z$ is the row of $q$ on $X$.
\end{lemma}

\begin{proof}
Choose the primes in order. Require $p=p_i$ to be $1$ modulo
eight, every prime of $X$ and every earlier auxiliary prime,
and $13$ modulo $431$. Prescribe its row including zeroes at
earlier auxiliaries. By Theorem~\ref{thm:graph} and
Lemma~\ref{lem:rowform} we can require
\[
              B_{X\cup\{p\}}|_{\ker\lambda_i}
                         =B_X|_{\ker\lambda_i}.
\]
Indeed $\ker A[X]=X$ and the single-space law applies.

Now insert $p$ in the presence of $q$ and any selected earlier
auxiliaries. Take $x,y$ in the displayed space of the lemma.
In the comparison above use the character of $p$ for both
insertions, with the same cocycles, primitive and global lift.
We check that the local contributions agree. At two, infinity,
the vertices of $X$ and the earlier auxiliaries the character
splits. At $p$ and $q$ the inputs are locally zero, so the same
coboundary lift works for both insertions, regardless of reduction.
At $431$ the quadratic extension is unramified of degree two.
All twisting parameters are units there, hence squares over that
extension. The induced Kummer conditions thus agree under the
common marking on $V$ and we may use the same local lift.
Everywhere else both conditions are good and unramified.
This proves equality of the changes, so the second insertion
also changes nothing on these inputs. Insert the chosen primes
in order.
\end{proof}

\subsection{The word and the density bound}

\begin{proof}[Proof of Theorem~\ref{thm:next}]
Take $X=U\oplus W$ on $h+2$ pairwise nonadjacent primes,
where $U=\langle a,b\rangle$ and $\dim W=h$. Use a smallest
strong blocking set in $W^\vee$ and extend its forms by zero
on $U$. Choose their auxiliary vertices by
Lemma~\ref{lem:keepform}. For a nonzero generator column
$w\in W$ choose $h-1$ of the forms spanning $w^\perp$ in
$W^\vee$. Use all of $X$ and just these auxiliaries for $S_w$.
Their independent columns force the auxiliary coordinates in
the kernel to vanish. Thus
\[
                 \ker A[S_w]=U\oplus\langle w\rangle .
\]
For the zero column use $a,b$ and any $2h-1$ auxiliaries, all
pairwise nonadjacent. There are enough since every nonzero
word of a minimal code has weight at least $h$ by Lemma~\ref{lem:marker}
and the Singleton bound gives $m(h,2)\ge2h-1$.
This kernel has dimension at least five.

Let $B$ be the restriction of $B_{X\cup\{q\}}$ to $\ker z$
in $X$. For each nonzero column detected in the sense that
$z$ is nonzero on $U\oplus\langle w\rangle$, the bit is $B$
evaluated on a basis of the surviving plane by
Lemma~\ref{lem:keepform}. Otherwise the bit is zero.
If $z|_U\ne0$, let $u$ generate $U\cap\ker z$ and choose
$v\in U$ with $z(v)=1$. Then
\[
                 d_{S_w}(q)=B(u,w+z(w)v).
\]
This is a linear functional of $w$, uniform in $W^\vee$ for
each such row by Lemma~\ref{lem:rowform}. Indeed the corrected
copies of a basis of $W$ together with $u$ form a basis of
$\ker z$. If $z|_U=0$, the formula instead is
\[
                 d_{S_w}(q)=z(w)B(a,b).
\]
In this case $z|_W$ is uniform and $B(a,b)$ is a fair bit
for each row. Both formulas include the zero coordinate.
The two cases have probabilities $3/4,1/4$. Applying the resulting
functional to generator columns padded to height $h$ proves
both laws and membership for every prime.

For an arbitrary pool, only $\dim K=3$ can give a nonzero bit.
The row detects this space with probability $7/8$, and then
the bit is fair by Lemma~\ref{lem:rowform}. This proves the
single-coordinate assertion.

Finally suppose a union of rows, possibly refined by fixed
congruences, gives the uniform law on $(x,y,x+y)$. Let $K_i$
be the three old kernels in the full vertex space. Each has
dimension three. Every selected row of positive density must
detect all three, since each conditional bit frequency is at
most $1/2$. Let $\tau_i$ be the wedge of a basis of $K_i$.
Contraction $\iota_z\tau_i$ is the basis wedge of the surviving
plane, as seen by choosing two basis vectors in $\ker z$.
The parity relation and the full translation law of
Lemma~\ref{lem:rowform} force
\[
                 \iota_z(\tau_1+\tau_2+\tau_3)=0
\]
on every selected row. If the selection has relative density
greater than $3/4$, its rows span the dual by uniformity of
rows. Thus $\tau_1+\tau_2+\tau_3=0$. The three spaces are
distinct. Contract by a functional vanishing on $K_1$ but
nonzero on $K_2$. The equal nonzero contractions on $K_2,K_3$
represent the same plane, so $K_2\cap K_3$ has dimension two.
For a row annihilating this plane, the contractions of
$\tau_2,\tau_3$ are multiples of its basis wedge. Their sum,
the contraction of $\tau_1$, lies on the same line. Three
nonzero elements of a binary line cannot sum to zero. Thus
each such row misses at least one of the kernels. This excludes
a quarter of all rows, a contradiction.
\end{proof}

\appendix
\section{Proof of the ordinary comparison}\label{sec:appendix}

Fix $D$ as in Theorem~\ref{thm:ordinary} and abbreviate $E=E_D$,
$P=\{p:p\mid D\}$. Write
\[
 F_j=\Q(\zeta_{2^{j+2}})^+,\quad F_\infty=\bigcup_j F_j,\quad
 \Gamma=\operatorname{Gal}(F_\infty/\Q),\quad
 \Lambda=\Z_2[[\Gamma]]=\Z_2[[t]]
\]
with $[5]=1+t$, using brackets for the image of an odd integer
modulo sign. For $p\in P$ set
\[
 g_p=[\Gamma:\overline{\langle[p]\rangle}],\qquad
 b_p=\begin{cases}2&a_p(E_0)\text{ even},\\0&a_p(E_0)\text{ odd},\end{cases}
 \qquad d(P)=2+\sum_{p\in P} b_pg_p .
\]
The bar denotes topological closure. Each index is finite since
$p$ has infinite order modulo sign in $\Gamma\simeq\Z_2$.
Here $b_p$ counts the multiplicity of the eigenvalue one on $V$.
At a transposition it is two, although the invariant dimension
in \eqref{eq:ord} is one. Let $\alpha$ be the unit root of
$X^2-a_2(E)X+2$, where $a_2(E)=\pm1$, and put $u=v_2(1-\alpha)$.

We will construct a measure and a compact module whose characteristic
series have order $d(P)$ modulo two. For the module we use an auxiliary
local condition with exact specialization. We compare it with the
classical Selmer dual twice, once in the tower and once at the base.
Only the latter comparison retains the local indices.

\subsection{The analytic degree}\label{sec:analytic}
On weight-two modular symbols for $\Gamma_0(431)$ take nonzero
rational eigenvectors $X_\pm$ with $T_2=-1,T_3=3$ and star sign
$\pm1$ under $r\mapsto-r$. Write $X(r)=X\{\infty,r\}$. Set
\[
 s_+=X_+(0),\qquad
 s_-=\sum_{a\bmod3}\chi_{-3}(a)X_-(a/3),\qquad
 Y_\pm=2X_\pm/s_\pm ,
\]
where $\chi_D$ is the primitive quadratic character of discriminant
$D$. Here and below a symbol on a path is extended by additivity.
The following finite computations specify the needed input.
\begin{itemize}
\item In the full rational space of dimension 73 the joint kernel
of $T_2+1,T_3-3$ has dimension two, splitting into two lines under
star. Both $s_\pm$ are nonzero.
\item On the 432 paths with bottom rows $(0,1)$ and $(1,r)$,
$0\le r<431$, the values of $Y_\pm$ are integral and equal modulo
two. Use $\{\infty,0\}$, $\{0,\infty\}$ and $\{0,-1/r\}$ for
$1\le r<431$. These rows exhaust the projective line modulo 431,
so continued fractions give the assertion on every rational path.
\item In order $a=1,5,9,13$ the differences
$Y_+(a/16)-Y_+(a/8)$ are $-6,-1,-8,-1$.
\end{itemize}
These checks use rational kernels, star projections and path
evaluation. Equivalently, on paths the Hecke relation uses
$r\mapsto lr$ and $r\mapsto(r+j)/l$ for $0\le j<l$ at $l=2,3$.

Define the even function
\[
 S_D(r)=\frac12\sum_{b\bmod n}\chi_D(b)Y_-(r+b/n),\qquad n=|D|.
\]
To see its scale, let $I(r)$ be the primitive of the normalized
weight-two newform of $E_0$ from infinity, with Fourier coefficients
$a_m(E_0)/m$. Use boundary values via vertical limits.
Its odd part is proportional to $X_-$ by the eigenline calculation.
Translating the whole primitive and summing with $\chi_D$ gives
$\tau(\chi_D)I_D(r)$, where $I_D$ is the corresponding primitive
for $E_D$ and $\tau(\chi_D)=i\sqrt n$. The odd part on the input
takes the even part on the output since $\chi_D$ is odd.
At $r=0$ the primitive equals the central value by Mellin integration.
Dividing by the same calculation at $-3$ gives
\[
 S_D(r)=\frac{\sqrt n}{\sqrt3\,L(E_{-3},1)}
           \frac{I_D(r)+I_D(-r)}{2},\qquad S_D(0)=R_D\in\Q .
\]
This derivation also holds when $L(E_D,1)=0$.

On each odd class $a\bmod 2^k$, $k\ge1$, assign mass
\[
 \alpha^{-k}\left(S_D(a/2^k)-\alpha^{-1}S_D(a/2^{k-1})\right).
\]
The Hecke relation
$\sum_{j=0}^1 S_D((r+j)/2)=a_2(E)S_D(r)-S_D(2r)$
gives compatibility. Push to $\Gamma$, pairing opposite classes
for $k\ge2$. The paired masses are integral by the path computation,
giving $\mathcal L_D\in\Lambda$. Its augmentation at $k=1$ is
\begin{equation}\label{eq:aug}
 \mathcal L_D(0)=(1-\alpha^{-1})^2R_D .
\end{equation}
At a nontrivial primitive even character $\psi$ of conductor $2^k$,
using compatible embeddings we obtain
\[
 \mathcal L_D(\psi^{-1})=\alpha^{-k}\tau(\psi^{-1})
 L(E,\psi,1)\frac{\sqrt n}{\sqrt3\,L(E_{-3},1)} .
\]
The second term cancels by primitivity and the first follows by
Gauss summation.

For the untwisted measure use $Y_+/2$ and the unit root for $E_0$.
The four differences above give $(1+t)+(1+t)^3=t^2+t^3$
modulo $(2,t^4)$ since the classes are successive powers of 5.
In the paired masses modulo two every unit character weight becomes
one, the unit roots become one, and $Y_-$ may be replaced by $Y_+$.
At each $p\in P$ the Hecke relation gives
\[
 \sum_{j=1}^{p-1}Y_+(r+j/p)
 =a_p(E_0)Y_+(pr)-Y_+(p^2r)-Y_+(r).
\]
Multiplication by $p$ permutes the other sets of shifts, so iteration
gives the sum over units modulo $n$ by the Chinese remainder theorem.
Scaling the argument by $p$ multiplies the measure by $[p]^{-1}$.
Thus the reduction is multiplied by
$\prod_{p\in P}(a_p(E_0)[p]^{-1}-[p]^{-2}-1)$.
A factor is a unit for odd trace and a unit times $([p]-1)^2$
otherwise. Since $[p]=(1+t)^{g_p z}$ with $z\in\Z_2^\times$,
the order of $[p]-1$ modulo two is $g_p$. We have proved
\begin{equation}\label{eq:degree}
 \ord_t(\mathcal L_D\bmod2)=d(P).
\end{equation}

\subsection{An auxiliary complex with exact specialization}
Write $T=T_2E$, $A=E[2^\infty]$ in this appendix.
The ordinary sequence $0\to T^+\to T\to T^-\to0$ is given by
reduction \cite[pp.~14--15]{Greenberg}. The quotient is unramified
of rank one with arithmetic Frobenius $\alpha$. Use superscripts
$\pm$ also after reduction or tensoring with $\Q_2/\Z_2$.
The twist is unramified at two, so the residual formal line is
unchanged. At 431 Tate uniformization gives primitive unipotent
inertia since the minimal discriminant has valuation one and the
possible splitting character is unramified. Inertia invariants
therefore commute with reduction modulo every power of two.

Let $\Sigma$ consist of $2,431,P,\infty$ and their lifts.
Write $G_j$ for the Galois group over $F_j$ unramified outside
$\Sigma$ and $k_j=F_{j,2}$. For $W=T,T/2^aT$ or $V$ take the
mapping fibre $C_j(W)$ of the map of continuous cochains
\begin{equation}\label{eq:complex}
 C^\bullet(G_j,W)\longrightarrow C^\bullet(k_j,W^-)
 \ \oplus\!
 \bigoplus_{v\mid431}
 \frac{C^\bullet(F_{j,v},W)}{C^\bullet_{\ur}(F_{j,v},W)} .
\end{equation}
The fibre is the cone shifted by $-1$. The unramified subcomplex
is inflated from the residue field on inertia invariants. We impose
no target at $P$. Define $C_\infty(W)$ over $\Q$ by tensoring the
coefficients with $\Lambda$ using inverse tautological action on
the second factor, with completed tensor products.

We describe the duality and control details because the residue
characteristic is two. Use \cite[I.2, I.4.10, I.5.1]{Milne}
and \cite[Sections 4.2 and 5.7.1.6--7]{Nek} for finite modules
of order invertible outside $\Sigma$.
\begin{itemize}
\item Global invariants vanish also for the Cartier duals at finite
coefficients. The residual image still contains a three-cycle over
a two-extension and the Weil pairing identifies the duals.
At a real place complex conjugation is a transposition on $V$.
A vector and its conjugate giving a basis modulo two lift to a
permutation basis of $T$, so higher and Tate cohomology vanish.
Global cohomology above degree two is detected at real places.
In degree two Poitou--Tate gives surjectivity onto the finite local
terms. These in turn surject onto degree two of both targets by
local and residue cohomological dimensions two and one. Consequently
$H^0(C_j)=0$ and $H^i(C_j)=0$ for $i>2$.
\item For $V$ the global and dyadic Euler characteristics in
dimensions both equal $-[F_j:\Q]$, using real invariant dimension
one and $\dim V^-=1$. Each odd quotient has Euler characteristic
zero. Thus the fibre has equal dimensions in degrees one and two.
\item Put $\omega_j=(1+t)^{2^j}-1$. Modulo $\omega_j$ the coefficient
module over $\Q$ is induced from $F_j$. Shapiro gives \eqref{eq:complex}
up to quasi-isomorphism, with corestriction as transition, also
on the unramified terms since the tower is unramified at 431.
The cochains are inverse limits of their finite versions, first in
the tower and then over powers of two. Quotient maps have continuous
set sections, and finite cohomology groups satisfy Mittag--Leffler.
Hence cohomology commutes with these limits, in particular in degree
three. Multiplication by $\omega_j$, and by two for the integral
module, gives the exact cochain sequences, using the inertia calculation
at 431. The resulting cohomology modules are compact and finitely
generated over their completed group rings by compact Nakayama
(their residual coinvariants inject into or are quotients of
finite-layer groups).
\end{itemize}
In particular, writing $M=H^2(C_\infty(T))$ and
$N_P=H^2(C_\infty(V))$, we have
\begin{equation}\label{eq:spec}
 H^2(C_\infty(W))/\omega_j=H^2(C_j(W)),\qquad M/2=N_P .
\end{equation}

\subsection{The quartic layer and the residual degree}
Let $B_j(P)$ be the classes in $H^1(F_j,V)$ unramified at
all odd primes outside $P$ whose dyadic projection to
$H^1(k_j,V^-)$ is zero. At 431 the target quotient has zero
$H^0$ and tests unramifiedness in degree one. The dyadic target
has invariant dimension one. Hence
\begin{equation}\label{eq:B}
 \dim_{\F}N_P/t^{2^j}=\dim H^1(C_j(V))=1+\dim B_j(P).
\end{equation}

First set $P=\varnothing$ in the residual complex, which is
independent of the twist apart from $P$. Take
$F=F_2=\Q(\pi)$ with $\pi=\zeta_{16}+\zeta_{16}^{-1}$,
$\pi^4-4\pi^2+2=0$, and $L=F(y)$ with $y^3-y-8=0$.
The permutation module on the roots is the sum of the constants
and the even-sum plane $V$. Shapiro and Kummer identify the classes
before the dyadic test with the norm kernel on squareclasses of
$L$ having even valuations away from two. Indeed restriction to
inertia splits over its orbits, each testing the corresponding
quadratic character on inertia in the extension. At odd residue
characteristic this tests even valuation, including above 431.

Here are the exact field computations and how they determine the
dimension. Form the degree-twelve compositum of the two indicated
polynomials. Its signature is $(4,4)$, its class group cyclic of
order four, and one of the three dyadic prime classes has odd
coordinate in this group. These checks use a certified class group
and the classes of the primes above two. Thus after inverting two
the class group vanishes, and that of $F$ has trivial two-part by
extension and norm of odd degree. Consequently the squareclasses
are represented by units away from two, of dimensions $4+4+3=11$
and $4+1=5$ modulo squares. Inclusion splits norm, so its kernel
has dimension six.

All three dyadic completions of $L$ identify with $k_2$. The unique
root with $y\equiv13\bmod32$ has $v_2((3y^2+7y)/8)<0$, so labels
the formal point. Call that place $f$. In the even-sum plane the
corresponding nonzero point has zero at $f$ and ones elsewhere.
The projection to the \'etale quotient is therefore coordinate $f$.
Project a two-unit $z$ to the norm kernel by $z\mapsto zN_{L/F}z$.
Its $f$ coordinate modulo squares is the product of its other two
coordinates. The class of $f$ is
trivial and those of the other primes are generators of the cyclic
group of order four. A principal ideal supported above two therefore
has valuations of the same parity at those other primes. The product
has even valuation, so the image lies in the five-dimensional unit
subspace of $k_2^\times/k_2^{\times2}$, of total dimension
$[k_2:\Q_2]+2=6$.

Here are witnesses for the reverse bound. Put $\beta=(y^2-y)/2$,
integral since two splits completely in the cubic field. Let
$[a,b,c,d]=a+b\pi+c\pi^2+d\pi^3$. Take the five elements
$y,\beta,\beta-\pi^2y,z_4,z_5$, where
\begin{align*}
 z_4&=[-4,23,1,-7]+[-9,7,3,-2]y+[-7,3,2,-1]\beta,\\
 z_5&=[17,20,-6,-5]+[13,19,-5,-5]y+[11,8,-4,-2]\beta .
\end{align*}
Their norms to $\Q$ are $4096,4096,1024,-4,2$, so all are two-units.
Pair the five projected coordinates by quadratic Hilbert symbols
against $\pi,1+\pi,1+\pi^3,1+\pi^5,1+\pi^7$ in that order.
Equivalently, multiply the two Hilbert symbols of the original
element against each test at the places other than $f$.
Writing $-1$ as one, with tests indexing rows, gives
\[
 \begin{pmatrix}
 1&0&1&0&1\\0&1&1&0&0\\0&0&1&0&1\\
 0&0&0&0&1\\0&0&0&1&1
 \end{pmatrix}.
\]
This is invertible. Thus $\dim B_2(\varnothing)=6-5=1$.

It follows that $\dim N_\varnothing/t^4=2$. A free summand or an
elementary divisor of length at least four would contribute four.
Thus $N_\varnothing$ has length two over $\F[[t]]$, and
$B_j(\varnothing)$ has dimension one for every $j\ge2$.
Restriction from $F_2$ is injective by absence of residual invariants.
It preserves the conditions, so all these classes descend from $F_2$.

\subsection{Relaxing the odd primes}
The old conditions are self-annihilating under local duality.
At two the residual module splits and the condition is the summand
$H^1(k_j,V^+)$. At odd primes unramified classes pair trivially by
residue field cohomological dimension one and have half the dimension
by local duality and Euler characteristic. Finite Poitou--Tate gives
exactness at the middle terms of
\[
 0\longrightarrow B_j(\varnothing)\longrightarrow B_j(P)
 \longrightarrow\bigoplus_{v\mid P}
  H^1(F_{j,v},V)/H^1_{\ur}(F_{j,v},V)
 \longrightarrow B_j(\varnothing)^\vee .
\]
Here $\vee$ denotes Pontryagin duality. Indeed the global localization
image is its own annihilator in the sum of local spaces. Allowing
adjustment by the old local subspaces leaves precisely the tests by
global classes satisfying those conditions.

Eventually the last arrow is zero. The old classes descend from
$F_2$ and are unramified above $P$. The residue degrees eventually
double at every step. For Frobenius of order three the unramified
space is zero. For order one or two the sum of Frobenius powers
over an extension of degree divisible by four kills the class.
At high levels there are $g_p$ primes above $p$, and the displayed
local quotient at each has dimension $b_p$, since the high two-power
of Frobenius is either the identity or still of order three.
By \eqref{eq:B} the dimensions of $N_P/t^{2^j}$ stabilize at $d(P)$.
Thus $N_P$ has length $d(P)$.

Now $H^1(C_\infty(V))$ has no $t$-torsion since $H^0(C_0(V))=0$.
Its quotients modulo $t^{2^j}$ inject into $H^1(C_j(V))$, of
bounded dimension. It is therefore zero. The reduction sequence
gives $M[2]=0$, and $M/2=N_P$ is finite. Lifts of an $\F$-basis
generate over $\Z_2$ by compactness, so
\begin{equation}\label{eq:free}
             M\text{ is free of rank }d(P)\text{ over }\Z_2 .
\end{equation}

\subsection{Comparison with the classical dual}\label{sec:local}
Let $X_j=\Sel_{2^\infty}(E/F_j)^\vee$ and $X=\varprojlim X_j$,
with transition dual to restriction. This is the dual of the direct
limit of the classical Selmer groups. At level $j$ put $k=k_j$ and
\[
 J_j=H^1(k,T)/E(k)^{\wedge}_2,\quad J'_j=H^1(k,T^-),\quad
 Z_j=\ker\Big(H^2(G_j,T)\to\bigoplus_{v\in\Sigma_f}H^2(F_{j,v},T)\Big),
\]
where the completion maps by Kummer. Let $Z'_j$ test degree two
only at 431 and on $T^-$ at two. We compare
\begin{align}
 0\to \cok(H^1(G_j,T)\to J_j)&\longrightarrow X_j
          \longrightarrow Z_j\to0,\label{eq:PT}\\
 0\to \cok(H^1(G_j,T)\to J'_j)&\longrightarrow H^2(C_j(T))
          \longrightarrow Z'_j\to0 .\label{eq:PTprime}
\end{align}

For \eqref{eq:PT} take inverse limits in finite Poitou--Tate with
self-dual Kummer conditions, using local Tate duality
\cite[I.3.2 and I.4.10]{Milne}. Equivalently quotient the local
terms by the annihilators of the discrete Kummer images.
At odd finite places $E(F_{j,v})\otimes\Q_2/\Z_2=0$, so the compact
annihilator is everything. Outside $\Sigma$ unramified classes for
$A$ vanish locally, since Frobenius minus one is surjective with
finite kernel at good odd primes. Real cohomology vanishes as above.
The dyadic quotient $J_j$ is free by Kummer, being a Tate module
of $H^1(k,E)$.

For \eqref{eq:PTprime} use the cohomology sequence of
\eqref{eq:complex}. The odd quotient at 431 has zero $H^1$ on $T$.
Indeed tame monodromy gives $H^1(I_v,T)=T_{I_v}(-1)$, free of
rank one by primitivity. Frobenius acts by the unramified splitting
sign divided by the residue cardinality and has no invariants there.
Degree two of this quotient is all of local degree two.

\subsubsection*{Local indices}
Put $e=\ell H^0(k,A)$ and $m=\ell H^0(k,A^+)$.
Total ramification gives $\ell H^0(k,A^-)=u$ and $0\le e-m\le u$.
\begin{itemize}
\item $U_j=(J'_j)_{\rm tors}$ has length $u$ by the rational
line sequence for $T^-$. It is the unramified subgroup
$T^-/(\alpha-1)T^-$. The image of $E(k)^{\wedge}_2$ is all of
$U_j$. Reducing division points projects the Kummer cocycle to
that of the reduction. Reduction on points is onto and over the
residue field the connecting map on $H^0(A^-)$ identifies the
completed group with this unramified cohomology.
\item The cokernel of $H^1(k,T)\to J'_j$ is the kernel of
$H^2(k,T^+)\to H^2(k,T)$. Its length is $u-(e-m)$ since the dual
map is $H^0(k,A)\to H^0(k,A^-)$, by the Weil pairing.
Thus $J_j\to J'_j/U_j$ has that same finite cokernel and is
injective. Both free ranks are $[k:\Q_2]$ by local Euler
characteristic and the local point rank.
\item By surjectivity of global degree-two localization,
\[
 \ell(Z'_j/Z_j)=e-m+\sum_{v\mid P}\ell H^0(F_{j,v},A).
\]
The dyadic kernel on $H^2$ has length $e-m$ by the previous
duality calculation. At $v\mid P$, inertia acts by a ramified
quadratic character on the original good representation, so
$A^{I_v}=V$. There are at most $g_p$ places above each $p$.
\end{itemize}

\subsubsection*{Why the errors disappear in the tower}
Denote the two left cokernels by $L_j,L'_j$, and put
$C^0_j=\cok(H^1(G_j,T)\to J'_j/U_j)$. The injection from $J_j$
carries the global image onto the global image since both arise
by the same localization. We obtain
\[
 L_j\hookrightarrow C^0_j,\qquad L'_j\twoheadrightarrow C^0_j,
 \qquad Z_j\hookrightarrow Z'_j .
\]
The respective error lengths are $u-(e-m)$, at most $u$, and at most
$u+2\sum_{p\in P}g_p$. These bounds are independent of $j$.

All maps commute with corestriction, summing over places above
each lower place. Localization has this property by the double
coset formula, Kummer classes map by point norm, and projection to
$T^-$ respects traces. For \eqref{eq:PTprime} the coefficient
projection under Shapiro is corestriction, including on the
unramified terms. For \eqref{eq:PT} apply finite duality to the
induced module from a higher layer and its trace to the original
module. The dual map is diagonal. Under Shapiro these are
corestriction and restriction, with local pairings summed by the
cup product projection formula and
$\operatorname{inv}_v\circ\operatorname{cor}_{w/v}=\operatorname{inv}_w$.
Thus the transition on $X_j$ is exactly dual restriction.
See \cite[Lemma 8.1.5 and Section 9.2.2]{Nek}.

Inverse limits preserve these exact sequences by compactness.
For a compatible element the nonempty compact fibres have compatible
lifts on any finite set of levels by lifting at the highest level.
A tower of groups of uniformly bounded order has finite limit since
any finite collection of distinct sequences is distinguished at one
common level. A bound on exponents alone would allow an infinite limit.
Thus the left terms compare up to finite groups through $\lim C^0_j$,
as do the right terms. Since $M$ is finite free over $\Z_2$,
the two sequences give finite generation of $X$ over $\Z_2$.
Finite modules disappear at height one in $\Lambda$. Additivity
of lengths at each such prime now gives
\begin{equation}\label{eq:char}
       \operatorname{char}_\Lambda X=\operatorname{char}_\Lambda M .
\end{equation}

\subsubsection*{What remains at the base}
At $j=0$ the two middle groups are finite together. When finite,
$H^1(G_0,T)$ is free of rank one. Its torsion vanishes by
$H^0(G_0,A)=0$, its degree-two group is finite by \eqref{eq:PT}
and local duality, and global Euler characteristic gives the rank.
Its map to the rank-one $J_0$ has finite cokernel and hence zero
kernel. Its image in $J'_0$ therefore meets $U_0$ trivially.
Subtract the lengths in \eqref{eq:PT} from those in
\eqref{eq:PTprime} and use \eqref{eq:spec} to obtain
\begin{align}
 \ell(M/tM)-\ell X_0
 &=u+\big(u-(e-m)\big)+(e-m)+\sum_{p\in P}\dim_{\F}V^{\Fr_p}
 \notag\\
 &=2u+\sum_{p\in P}\dim_{\F}V^{\Fr_p}.\label{eq:local}
\end{align}

\subsection{Rational divisibility and the integral conclusion}
Let $f_M(t)$ be the characteristic polynomial of $t$ acting on
the free $\Z_2$-module $M$. The presentation by $tI$ minus the
action matrix shows that it generates the characteristic ideal.
It is distinguished of degree $d(P)$ since $t$ acts nilpotently
modulo two. Its constant term has valuation $\ell(M/tM)$, with
both sides infinite when the determinant vanishes.

Apply \cite[Theorem 17.4(1)--(2)]{Kato} to the weight-two newform
of $E$, a quadratic twist of the form of $E_0$, good ordinary
at two. We use divisibility only at height-one primes away from
two. The hypothesis $p\ne2$ of part (3) precludes its use here. To specify the comparison, take the
lattice $T_2E(-1)$ and $r=1$ in \cite[Sections 14.1 and 17.3]{Kato}.
The full cyclotomic Selmer dual there is the classical dual twisted
by $+1$. Untwist and take the real component after inverting two.
This gives $X[1/2]$. Between the full and real layers the composites
of restriction and corestriction are multiplication by two and the
norm, and these maps preserve the local point conditions.

More explicitly, on the full cyclotomic group ring over $\Z_2$
with two inverted use the map
\[
 \Phi([a])=\kappa(a)[\bar a],\qquad
 \bar a\in\Gamma=\Z_2^\times/\{\pm1\},
\]
where $\kappa$ is the cyclotomic character. This picks the odd
component before untwisting and the even component afterwards.
If $\mathcal L_{\mathrm K}$ denotes Kato's series, the resulting statements are
\[
 \operatorname{char}_{\Lambda[1/2]}(X[1/2])\ \supseteq\
 (\Phi(\mathcal L_{\mathrm K})),\qquad
 \Phi(\mathcal L_{\mathrm K})(\psi^{-1})=\mathcal L_{\mathrm K}(\kappa\psi^{-1})
                 =C_D\,\mathcal L_D(\psi^{-1})
\]
with a fixed nonzero scalar $C_D$. Indeed in \cite[Theorem 16.2]{Kato}
the sign $(-1)^{k-r-1}\psi(-1)$ is $+1$ at weight $k=2$, $r=1$
for all even characters including the trivial one. At conductor
$2^a>1$ one has $2^a/\tau(\psi)=\tau(\psi^{-1})$, and the trivial
specialization has both ordinary factors as in \eqref{eq:aug}.
Use compatible
roots of unity and rational differential and Betti choices with
both sign projections nonzero. The scalar can be taken from any
nonzero specialization, which exists by \eqref{eq:degree} and
Weierstrass preparation. The interpolation ratios are algebraic
by the rational symbols. Bounded series agreeing at all finite
characters agree identically by the same preparation theorem.
The scalar is a unit after inverting two.

Consequently \eqref{eq:char} gives $f_M\mid\mathcal L_D$ over
$\Lambda[1/2]$. Both series have order zero at the prime $(2)$,
so divisibility holds over $\Lambda$ by factoriality. Their orders
modulo two agree by \eqref{eq:degree} and \eqref{eq:free}, hence
the quotient is a unit. At augmentation \eqref{eq:aug} gives
$2u+v_2(R_D)=\ell(M/tM)$. If this is infinite the simultaneous
finiteness criterion gives \eqref{eq:ord}. Otherwise cancel $2u$
in \eqref{eq:local}. This proves Theorem~\ref{thm:ordinary}.

\section{Reproducing the finite checks}\label{sec:verification}
The accompanying source archive includes \texttt{symbols.gp}
(PARI/GP) for the symbols and quartic calculation and
\texttt{verify.py} (SageMath) for the ideal classes, theta
coefficients and binary matrices. The former also checks the
projection on a full set of eleven two-unit generators using
the five displayed tests and $1+\pi^8$. The field step uses
\texttt{bnfcertify} before using the class group and two-units.
The ideal enumeration uses integral bases and unimodular reductions.
For efficient exact counts let the ternary Gram matrix have first
row $(a,b,c)$, with lower block $G_0$. Write
\[
 \begin{pmatrix}A&B\\B&C\end{pmatrix}
  =\frac{aG_0-(b,c)^{\mathsf T}(b,c)}{431}.
\]
On every contributing lattice this matrix is integral,
$AC-B^2=4a$ and $431\nmid a$. A vector of norm $n$ satisfies
\[
  l^2+431(Ay^2+2Byz+Cz^2)=an,\qquad l=ax+by+cz .
\]
For the tested $n$ take one of the opposite nonzero roots of $an$
modulo 431 and enumerate $|l|\le\sqrt{an}$ in that class. This
counts one of each opposite pair. With $m=(an-l^2)/431$, test
$|y|\le\sqrt{Cm/(4a)}$ and $(Cz+By)^2=Cm-4ay^2$ for both possible
roots, counting zero once and retaining integral $z,x$.

The script compares nine exact symbol ratios with squared lattice
counts. The opening table uses direct counts. For the nine-prime example the
script counts the 300 pair coefficients on the 25 primes, checks
the required edges, and evaluates all sixteen rows at all sixteen
witnesses by six-vertex determinants using \eqref{eq:match}.
For Section~\ref{sec:matrices} it counts 27 coefficients directly,
including the seven maximal minors in the two examples. It checks
the block rank formula on every subarray of all $2$ by $3$ matrices
with each of the eight alternating moving blocks. The table's
Selmer dimensions use the kernel identification.
For Section~7.5, \texttt{nonlinear.py} builds affine matrices and
checks their determinants against truth tables, including all
four-bit functions at $(a,b,t)=(1,1,2)$.

For Sections~7.6--7.7, \texttt{gray.py} compares the octacode
with both arrays and checks the pair adjacencies for all 256 words
in each. It counts the sixteen coefficients of the
displayed word directly. For the three by eight transpose it
checks all $256\cdot16$ readings by direct lattice counts at
repeated indices, using 126 pair checks and 124 five-factor
indices. It also checks the two determinant constructions for
small generators and the binary bases through dimension ten.

For Section~7.8 it verifies the complementary minors and the
Selmer dimensions for both arrays. The additional table with
fixed primes $13,73,137$ uses 190 distinct output indices.
The checker counts each coefficient directly and tests the
valuations. The group interpretation uses the length and pairing
arguments in the paper. A separate two-descent with PARI/GP
checks the dimensions and first pairings at these indices and
at $77797239$.

For Section~\ref{sec:small} the script tests all 1023 hyperplanes
and verifies the weight identities as linear relations over
$\Q$. It applies the listed distance bounds to the seventeen rows.
The external exclusions in the last rows are inputs.

For the joint constructions, \texttt{pools.py} uses \texttt{counts.cpp}
for the same lattice calculation at 1642 pair indices. It checks the
active block and the helper evaluations, and tests every selected
support. Edges among helpers can be arbitrary by the basis argument.
The finite exclusions in Appendix~\ref{sec:jointproof} use
\texttt{joint.cpp} and \texttt{pools.py}.

For Section~\ref{sec:next}, \texttt{second.py} tests all rows and
alternating forms on the surviving space at $h=2,3,4$ and all
triples of three-spaces in dimension four. These are binary checks.
The pairing comparison and prime choices are proved in the text.

\section{Proof of the joint bounds}\label{sec:jointproof}

\subsection{An exact test for both costs}
We first give a decision criterion valid even when there is no
known classification of optimal codes. It tests a shortest blocking
set using ranks, without searching through all sets of readings.

For $h\ge8$ let $D$ run over the shortest strong blocking sets and
split $D=X\sqcup Y$ with $X$ spanning. Write $a=|X|$, $W$ for
its evaluation space and $w=uX$. Choose an alternating form $P$
on $\F^a$ with radical $R\supseteq W$. For each helper $j\in Y$
choose a functional $\lambda_j$ on $R$ extending $w\mapsto u d_j$,
where $d_j$ is its column. Let $\lambda:\F^Y\to R^*$ have
these columns. Choose one alternating form $B$ on $\ker\lambda$.

For $u\ne0$ put $T=\operatorname{supp}w$, $J=\{j\in Y:u d_j=0\}$,
$\lambda_J=\lambda|_{\F^J}$, and $P[T]=P|_{\F^T}$.
Write $L=L(h)$. The conditions for the two tests are
\begin{align}
 R\cap\F^T\cap\bigcap_{j\in J}\ker\lambda_j&=\langle w\rangle,
 & 2|T|-\operatorname{rank}P[T]&\le L,\label{eq:localpool}\\
 \operatorname{rank}P+2\operatorname{rank}\lambda_J+
 \operatorname{rank}(B|_{\ker\lambda_J})&\ge L-2 .
 \label{eq:globalpool}
\end{align}

\begin{proposition}[Rank criterion]\label{prop:rankcost}
For $h\ge8$, $N_{\le}(h)=N(h)$ exactly when some such data
satisfy \eqref{eq:localpool} for all $u\ne0$. For $N_{=}(h)=N(h)$
require also \eqref{eq:globalpool} for all $u\ne0$.
\end{proposition}
\begin{proof}
In any realizing graph take the forced columns of Section~2.
Minimal size rules out repetitions and zero columns. Restrict its
form to the active space to obtain $P$. Split off a nonsingular
complement to $R$ by subtracting active vectors from the helpers.
On $R$ the helper pairings are the $\lambda_j$. The corrected helper
form restricts to $B$ on $\ker\lambda$. Conversely, extend $B$
arbitrarily to the helper space and use zero pairings with the
nonsingular complement. This builds a graph.

Only active vertices and $J$ are eligible for a reading of $w$.
In their full form the radical supported on $T$ is the intersection
in \eqref{eq:localpool}. The full rank is the left side of
\eqref{eq:globalpool}. Indeed, after removing the nonsingular
complement, a helper component must lie in $\ker\lambda_J$.
Its pairing with this kernel must vanish, and this is sufficient
to solve for the component in $R$, up to the annihilator of the
helper forms. Counting dimensions gives the formula.

Starting with $T$, one must kill every direction of the radical of
$P[T]$ except $w$. Each added vertex kills at most one. Under the
first condition in \eqref{eq:localpool}, the remaining eligible
vertices supply independent forms killing exactly those directions.
As in the hyperplane basis construction, the resulting kernel is
the desired line. The least factor count is therefore
$2|T|-\operatorname{rank}P[T]$. Every even count from this minimum up to the full
rank plus two is possible. Split off a nonsingular complement to
the line in the current support. If the full rank is larger, two
of the remaining coordinate vectors, projected off this complement,
pair nontrivially. Adding both preserves the line and raises the
rank by two. This argument uses the original coordinate vertices,
even when the full rank was computed after a change of basis.

It remains to read zero. Write $t$ for the greatest active weight
and $r$ for the rank of the active zero columns at a maximizing
word. The argument of Section~3 gives $t+h-r\le L$, and applies
once the nonzero readings are available. Choosing a functional
equal to one on a basis of those zero columns and adding the
maximizing functional gives two weights with sum at least $t+2r$.
Hence
\[
 t=h+s,\quad 0\le s\le b,\qquad p+s\le r\le\lfloor t/2\rfloor .
 \tag{*}
\]
Here $t\ge h$ since the support spans. In particular $a\ge h+p$.
Also $a\le\sum_{j\ge0}\lfloor t/2^j\rfloor$. Indeed, off a
maximum support the new maximum weight is at most $\lfloor t/2\rfloor$
by the same two-word argument, and we may iterate.
This sum is at most $h+L-4$ for $h\ge8$. For $8\le h\le15$ the
upper estimates at $t=h+b$ are $15,18,22,25,22,25,31,34$,
respectively, and for $h\ge16$ use $2(h+b)-1$.
If $a\ge L-1$, any $L-1$ active vertices have rank at most
$a-h\le L-4$. Otherwise augment all active vertices to $L-1$
as above. There are enough vertices since every blocking set has
at least $2h-1$ points by the weight inequalities in Lemma~4.2.
\end{proof}

\subsection{Lines forced by a maximum word}
We now use (*) for any realizing pool at the optimal limit.
For $b=0,1$ we prove that the forced columns contain $p$
independent lines. In dimension ten we need only three. In the
latter case we assume minimum pool size, so all columns are distinct.

If $s=0$, use the support basis as coordinates. Every other
active column has even weight, since it vanishes on the maximum
word. Their coordinate supports are disjoint, since flipping one
basis bit cannot increase the maximum. At least $p$ such columns
are needed by (*). For $b=0,1$ they all have weight two. For
$h=10$ at least three have weight two. These give the required lines.

For $s>0$ let $U$ be the span of the active zero columns and
choose $r$ of them as a basis. Group the $t$ support columns by
their images modulo $U$. The distinct images span dimension
$h-r$, and a functional takes value one on all of them. Thus any
three different images are independent. In each group subtract
a representative, leaving offsets $v\in\F^r$. Prescribe ones on
the chosen zero basis except at a set $I$ and extend this functional
arbitrarily. The signed sum of the evaluations on the support
has absolute value at most
\[
                   t-2r+2|I|.
\]
Indeed the two complementary evaluations on the support both
have at least $r-|I|$ additional ones. Each group's contribution
is, up to sign,
\[
                 F_G(I)=\sum_{v\in G}(-1)^{|v|+v\cdot 1_I}.
\]
Here $|v|$ is weight. Averaging the square over extensions kills
cross terms by distinctness of the images. If all images are
independent we can also attain $\sum_G |F_G(I)|$.

In the cases left, $t-2r$ is zero or one. At $I=\varnothing$
every group is balanced, except for one group of odd size when
$t$ is odd. Each pair group has difference of odd weight in $U$.
These differences have disjoint supports. Indeed, toggling one
basis bit makes each affected pair contribute magnitude two.
For even $t$ two such pairs violate the square bound. For odd
$t$ two would exhaust the square bound together with the odd
group. These three contributions can be aligned, giving five
instead of at most three. A unit pair difference gives a line
with the corresponding zero basis column. Such lines are independent
whenever the group images are independent.

Suppose first $b=1$. Then $s=1$, $r=p+1$, $t=2r$. There are
at least $p$ groups. With $p+1$ pairs all differences are units
and we choose $p$ independent images. Otherwise there are $p-1$
pairs and one group of four, with independent images. If all pair
differences are units, flip any subset of these units. The pairs
use the entire allowance, so the four-group sum vanishes for all
these flips. By character orthogonality the even and odd offsets
agree as multisets on the flipped positions. Matching them there
gives an odd difference on the two remaining positions, hence
one further independent line.

The only other possibility has one pair difference of weight
three and $p-2$ unit differences. Flipping any subset of the
units and at most one of the three remaining positions again
forces balance in the four-group. Fixing one of the three positions,
orthogonality now matches opposite parities on the units and that
position. We obtain a unit difference at some other position $j$
of the three. There are no further active zero columns beyond
the chosen basis. In fact for no flip or any one flip, the pair
signs can be chosen to reach weight $t$ using just the support
and this basis. An extra zero column must therefore vanish on all
these assignments, which span $U^*$. Now flip $j$ alone, orient
the affected pair to give two ones and choose the four-group sign
so the two offsets differing at $j$ both give zero. This is again
a maximum word. Its $r$ zeros contain a line, contrary to (*).
This finishes the necessity proof for $b=1$.

For $h=10$, first take $s=1$. Then $r=5$ and $t=11$.
Six groups give five unit pairs and a singleton. Among five groups
there are either four pairs and a triple, or three pairs, a
four-group and a singleton. Four pairs must have unit differences.
Three pairs suffice unless one difference has weight three.
In that case the four-group argument just given supplies a third
unit line. The singleton uses the extra one in the allowance.

Finally $s=2$, $r=6$, $t=12$. With at least five groups we have
at least four pairs and at least three of their differences are
units. For exactly four groups the images are independent.
The sizes are $(2,2,2,6)$ or $(2,2,4,4)$.

Suppose two pair differences have weight three. They partition
the six positions into triples. Flipping at most one position in
each triple spends the entire allowance on the pairs, so each
four-group stays balanced. Write its even offsets as $0,a$ and
odd ones as $v,w$. Single flips give $a_j=v_j+w_j$ over the
integers, so $v,w$ have disjoint supports. If neither is a unit,
they too partition the six positions into triples. Flip one
position from each of $v,w$, choosing them in different pair
triples. This makes all four signs agree, a contradiction.
Thus a four-group has a unit difference at some position $j$.
As in the $b=1$ case there are no extra active zeros, since no
flip and every single flip can attain weight twelve. Flipping
$j$ alone and orienting the affected pair to give two ones and
the two offsets differing at $j$ to give two zeros yields a
maximum word whose six zeros contain a line. This contradicts (*).

For the remaining cases we give the enumeration in
\texttt{joint.cpp}, function \texttt{groups}. If three pairs give
units we are done. Otherwise permute the six positions so the
pair differences are consecutive disjoint blocks, all singletons
except possibly the last. For three pairs its size is three. For
two pairs it is one, three or five. For each larger group include offset zero and choose all
distinct remaining offsets so that exactly half have odd weight.
Discard a group if its absolute sum plus those of the pairs
exceeds $2|I|$ for any of the 64 masks. The numbers left for one
larger group are respectively $153,610,88,30$.
For every completion test the total allowance and rank six of
the within-group differences. This rank is necessary since the
support spans and the four images are independent. In every
surviving case three distinct groups have unit differences at
three distinct positions. This proves the claimed obstruction.

\subsection{Excluding three independent lines}
It remains to show that no minimal binary $[26,9]$ or $[29,10]$
code contains three independent lines among its generator columns.
We use finite exhaustion. Choose coordinates so the
three lines occupy the last six basis directions in pairs. On each
line the restriction is $000$ or one of the three weight-two words.
Shortening on all nine positions leaves a code $G$ of dimension
$d=h-6$ and length $l=3h-10$, with distance at least $h$. Both
$(l,d)=(17,3),(20,4)$ meet the Griesmer bound
$\sum_{j=0}^{d-1}\lceil h/2^j\rceil$. To recall the bound, deletion
of the support of a minimum word of weight $w$ reduces dimension by
one and leaves distance at least $\lceil w/2\rceil$ by the residual
argument of Section~4. Iterate starting at $w\ge h$.
In particular $G$ has no zero column.

Write the weight at $u\ne0$ as $h+e(u)$ and let $E$ contain
$e(u)$ copies of $u$. Its size is $l2^{d-1}-h(2^d-1)$, either
five or ten. By summing the weights on the two sides of the
hyperplane defined by $x\ne0$, its column multiplicity is
\[
       \frac{h-|E|+2\#\{u\in E:u\cdot x=1\}}{2^{d-1}} .
\]
Enumerate all multisets of this size on the nonzero $d$-bit masks
and require nonnegative integral multiplicities. There are 49 and
693 labelled possibilities. Applying every invertible change of
basis to the following multisets covers them all. An exponent
denotes repetition.
\[
\begin{array}{c|l|r|r|r}
h&E&\text{candidate lines}&\text{first choices}&
   \text{pairwise compatible triples}\\ \hline
9&1^3,2,3&15552&2&20\\
9&1^2,2,4,6&15552&3&91\\
10&1^6,2^2,3^2&254976&12&423532\\
10&1^4,2^2,4^2,6^2&179840&75&1758198\\
10&1^2,2^2,4^2,8^2,15^2&145872&53&1255321
\end{array}
\]

On the remaining $l$ coordinates each line gives a two-dimensional
subspace of $\F^l/G$. Indeed a nonzero combination on the three
lines cannot have zero coset, since its line weight is at most
six. Represent cosets by clearing an information set of $G$.
For a sum $z$ of nonzero cosets on $j$ different lines require
every word in $z+G$ to have weight in
$[h-2j,l+10-h-2j]$ by the two weight bounds. Also require each
to meet every nonzero word of $G$. For two disjoint nonempty
sets of lines the two cosets must meet word by word, since the
line positions give no common one.

The program first makes every unordered triple $a,b,a+b$ of
distinct nonzero cosets passing the single-line tests. It takes
one first choice per orbit under verified permutations preserving
$G$, using swaps of equal columns and linear symmetries of the
column multiset. The other two choices are unrestricted except
for pairwise tests and are taken in either order once. This gives
the last column. For every choice of one nonzero coset from each
line, impose the three-line weight and intersection tests, including
all three splits of one line against two. No triple survives.
Thus three independent lines are impossible at either length.
The upper constructions and the evenness of the factor limit now
give the asserted values of $N_{\le}$ and the two tradeoffs.

\subsection{The constant count in dimension six}
Use the unique minimal $[15,6]$ code up to equivalence
\cite[p.~13]{CK}, with columns $9,37,53,19,59,15,63,34,28$
then $I_6$ (top bit first, weight one). By (*) retain only
spanning $X$ with $|X|=6+c\ge8$. For $u\ne0$ with active weight
$t_u$ and vanishing helpers $J$, we need
\[
 t_u+6-r_X(u)\le10,\qquad 2t_u-c\le10,\qquad
 c+|J|+r_Y(u)\ge8 .
\]
The first is the forced-column bound. The second uses
$\operatorname{rank}P\le c$. For the third, the full eligible space
has at least $6-r_Y(u)$ active radical directions and ten factors
require rank at least eight. Testing all $2^{15}$ choices
(\texttt{six} in \texttt{pools.py}) leaves none. Thus $N_{=}(6)=16$,
as claimed in Theorem~\ref{thm:jointcost}. Whether $N_{=}(9)=27$ remains open here.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}